\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.25in,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage[shortlabels]{enumitem}
\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\textup{(\alph*)}}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=green!40!black,urlcolor=blue!45!black,bookmarksnumbered=true,pdfusetitle]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{mainthm}{Theorem}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\bff}{\mathbf{f}}
\newcommand{\bg}{\mathbf{g}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\MHL}{\mathcal{M}^{\mathrm{HL}}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pv}{\operatorname{p.v.}}

\newcommand{\stat}{\mathrm{stat}}
\newcommand{\widecheck}[1]{{#1}^{\vee}}

\title[Curved simplex Hilbert transforms in dimensions four and up]{Curved Simplex Hilbert Transforms in Every Dimension \texorpdfstring{$N \ge 4$}{N >= 4} and Anisotropic Twisted Paraproducts}
\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}
\date{\today}

\begin{document}

\begin{abstract}
Durcik, Fraccaroli and Roos proved $L^p$ bounds for the curved simplex Hilbert transform $\cT_N(\bff)(x)=\pv\int\prod_{n=1}^N f_n(x+t^ne_n)\,dt/t$ on $\R^N$ for $N=3$ and identified the anisotropic $N$-dimensional twisted paraproduct as the obstruction for $N\ge4$. We prove that $\cT_N$ is bounded from $L^{p_1}\times\dots\times L^{p_N}$ to $L^p$ on the entire open Banach range for every $N\ge3$, which settles $N\ge4$ and extends the known range for $N=3$; the bounds also cover the $L^1$-target hyperplane and an open region with $p<1$. Along the way we bound anisotropic twisted paraproducts with arbitrary positive real scaling weights in the full range $p_n\in(1,\infty)$, with weak-type estimates on the $L^1$ boundary, assuming only $N+1$ pure directional symbol derivatives when $p \ge 1$. The mechanism is a weighted dyadic martingale model with staggered multiscale grids, transferred to the continuum by random tent averaging and combined with polynomial smoothing.
\end{abstract}

\maketitle

\section{Introduction}

For $N\ge 2$ let $e_1,\dots,e_N$ be the standard basis of $\R^N$. Durcik, Fraccaroli and Roos~\cite{DFR26} introduced the \emph{curved $N$-dimensional simplex Hilbert transform}
\begin{equation}
\cT_N(\bff)(x) := \pv\int_{\R}\prod_{n=1}^N f_n(x+t^n e_n)\,\frac{dt}{t}, \qquad x\in\R^N,
\end{equation}
acting on $N$-tuples of Schwartz functions on $\R^N$. For $N=2$ this is the curved triangular Hilbert transform bounded by Christ, Durcik and Roos~\cite{CDR21}, and Durcik, Fraccaroli and Roos~\cite[Theorem~1]{DFR26} proved $L^{p_1}\times L^{p_2}\times L^{p_3}\to L^p$ bounds for $N=3$ when $p\in(1,4/3)$ and $p_i\in(1,4)$, using their bound for the three-dimensional anisotropic twisted paraproduct~\cite[Theorem~4]{DFR26}. Their proof splits $\cT_N$ into a high-frequency part controlled by a smoothing inequality, a low-frequency part, and an \emph{anisotropic twisted paraproduct}, and they write that ``in the higher-dimensional cases $N\ge4$, the main obstruction lies in this third component: no bounds are currently known for the twisted paraproduct $\Gamma_N$ when $N\ge4$''~\cite[\S1]{DFR26}. Shortly afterwards Durcik and Roos~\cite{DR26} bounded the \emph{isotropic} higher-dimensional twisted paraproduct in the open Banach range, leaving the anisotropic case, and with it $\cT_N$ for $N\ge4$, open.

We resolve both questions. Write $\Delta_N$ for the open Banach simplex of exponent tuples $(p_1,\dots,p_N)\in(1,\infty)^N$ with $1/p:=\sum_n 1/p_n<1$. The flagship consequence is that for $N=4$ (and every $N\ge4$),
\begin{equation}\label{eq:flagship}
\norm{\cT_N(\bff)}_{L^p(\R^N)}\le C_{N,\vec p}\prod_{n=1}^N\norm{f_n}_{L^{p_n}(\R^N)}\qquad\text{for all }(p_1,\dots,p_N)\in\Delta_N.
\end{equation}

\subsection*{Conventions}
We use $\widehat g(\xi)=\int g(x)e^{-2\pi i x\cdot\xi}\,dx$. For $f$ on $\R^N$, $\phi\in L^1(\R)$ and $n\in[N]:=\{1,\dots,N\}$, write $(f*_n\phi)(x):=\int f(x-te_n)\phi(t)\,dt$ and $\phi_\lambda(y):=2^\lambda\phi(2^\lambda y)$ for $\lambda\in\R$. For weights $\alpha\in(0,\infty)^N$ put $\bar\alpha:=\sum_n\alpha_n$, $\alpha_{\min}:=\min_n\alpha_n$, $\alpha_{\max}:=\max_n\alpha_n$,
\[
D^\alpha_r y:=(r^{\alpha_1}y_1,\dots,r^{\alpha_N}y_N),\qquad \delta^\alpha_k:=D^\alpha_{2^k},\qquad \rho_\alpha(\xi):=\sum_{n=1}^N\abs{\xi_n}^{1/\alpha_n}.
\]
We write $\rho^*_\alpha$ for the same quasi-norm applied in the spatial variable $t$. For $x\in\R^N$, $x_{\hat\imath}\in\R^{N-1}$ denotes the coordinates other than $x_i$, and $\MHL_i$ is the one-dimensional centred Hardy--Littlewood maximal operator acting in coordinate $i$. Finally, $\norm{G}_{L^{p,\infty}}:=\sup_{\lambda>0}\lambda\abs{\{\abs G>\lambda\}}^{1/p}$.

\subsection{Main results}
The \emph{anisotropic twisted paraproduct} attached to a tempered distribution $K$ on $\R^N$ is
\[
\Gamma_N(\bff)(x):=\Big\langle K,\ t\mapsto\prod_{n=1}^N f_n(x+t_ne_n)\Big\rangle .
\]
We assume $\widehat K$ is represented by a function $m$ (so $\widehat K$ has no atom $\partial^\beta\delta_0$ at the origin; such an atom destroys boundedness, see Lemma~\ref{lem:setup}) satisfying the \emph{pure directional} anisotropic Mihlin--H\"ormander condition of order $s$:
\begin{equation}\label{eq:MH}
\abs{\partial_{\xi_j}^r m(\xi)}\le M\,\rho_\alpha(\xi)^{-\alpha_j r}\qquad(\xi\ne0,\ j\in[N],\ 0\le r\le s).
\end{equation}
The source problem asks for \eqref{eq:MH} with all mixed derivatives and integer weights such as $\alpha=(1,2,\dots,N)$; we need much less.

\begin{mainthm}[Anisotropic twisted paraproducts]\label{thm:A}
Let $N\ge2$, $\alpha\in(0,\infty)^N$, $0<p<\infty$, and $s(N,p):=\lfloor N/\min(p,1)\rfloor+1$; thus $s=N+1$ when $p\ge1$. Assume \eqref{eq:MH} with $s=s(N,p)$ and $M \ge 0$.
\begin{enumerate}
\item If $p_1,\dots,p_N\in(1,\infty)$ and $1/p=\sum_n1/p_n$ \textup{(}so $1/N<p<\infty$\textup{)}, then $\norm{\Gamma_N(\bff)}_{L^p}\le C(N,\alpha,\vec p)\,M\prod_n\norm{f_n}_{L^{p_n}}$ for all Schwartz $\bff$.
\item If $p_1,\dots,p_N\in[1,\infty)$ with $\min_n p_n=1$ and $1/p=\sum_n1/p_n$ \textup{(}so $1/N\le p<1$\textup{)}, then
\[
\norm{\Gamma_N(\bff)}_{L^{p,\infty}}\le C(N,\alpha,\vec p)\,M\prod_n\norm{f_n}_{L^{p_n}} .
\]
\item In the setting of \textup{(a)}, the restriction of $K$ to $\R^N\setminus\{0\}$ is a locally integrable function $K_{\mathrm{loc}}$, and the truncations
\[
\Gamma_{N;\varepsilon,R}(\bff)(x):=\int_{\varepsilon<\rho^*_\alpha(t)<R}K_{\mathrm{loc}}(t)\prod_nf_n(x+t_ne_n)\,dt
\]
converge absolutely almost everywhere and satisfy $\sup_{0<\varepsilon<R<\infty}\norm{\Gamma_{N;\varepsilon,R}(\bff)}_{L^p}\lesssim_{N,\alpha,\vec p} M\prod_n\norm{f_n}_{L^{p_n}}$ for all $\bff\in\prod_nL^{p_n}$. Moreover, there is a function $e$ on $(0,\infty)$ with $\abs{e}\lesssim_{N,\alpha}M$ and $e(\varepsilon)-e(1)=\int_{\varepsilon<\rho^*_\alpha\le1}K_{\mathrm{loc}}$ for $0<\varepsilon\le1$, such that $\Gamma_{N;\varepsilon,R}(\bff)-e(\varepsilon)\prod_nf_n\to\Gamma_N(\bff)$ in $L^p$ as $\varepsilon\downarrow0$, $R\uparrow\infty$, for all $\bff\in\prod_nL^{p_n}$.
\end{enumerate}
In \textup{(a)} and \textup{(b)}, $\Gamma_N$ extends uniquely to $\prod_nL^{p_n}$.
\end{mainthm}

For pairwise distinct positive integers $\alpha=(\alpha_1,\dots,\alpha_N)$ set $\cT_\alpha(\bff)(x):=\pv\int\prod_nf_n(x+t^{\alpha_n}e_n)\,dt/t$, so that $\cT_{(1,\dots,N)}=\cT_N$.

\begin{mainthm}[Curved simplex Hilbert transforms]\label{thm:B}
Let $N\ge2$ and let $\alpha\in\Z_{>0}^N$ have pairwise distinct entries. There is $\delta_{N,\alpha}\in(0,1)$ such that the following hold.
\begin{enumerate}
\item If $p_1,\dots,p_N\in(1,\infty)$ satisfy
\begin{equation}\label{eq:Brange}
\frac1p:=\sum_{n=1}^N\frac1{p_n}<1+\delta_{N,\alpha}\min_{n}\min\Big(\frac2{p_n},\,1-\frac1{p_n}\Big),
\end{equation}
then for Schwartz $\bff$ the principal value exists at every point and in $L^p$, and $\norm{\cT_\alpha(\bff)}_{L^p}\le C_{N,\alpha,\vec p}\prod_n\norm{f_n}_{L^{p_n}}$. The range \eqref{eq:Brange} contains all of $\Delta_N$, the whole hyperplane $\sum_n1/p_n=1$, and an open set with $p<1$.
\item If moreover $p\ge1$, the truncations $\cT_{\alpha;\varepsilon,R}(\bff):=\int_{\varepsilon<\abs t<R}\prod_nf_n(x+t^{\alpha_n}e_n)\,dt/t$ satisfy $\sup_{\varepsilon<R}\norm{\cT_{\alpha;\varepsilon,R}(\bff)}_{L^p}\le(C_{N,\alpha,\vec p}+8\log2)\prod_n\norm{f_n}_{L^{p_n}}$ and converge to $\cT_\alpha(\bff)$ in $L^p$ for all $\bff\in\prod_nL^{p_n}$.
\item For every $0<p<\infty$ and $p_n\in[1,\infty]$ with $\sum_{n=1}^N1/p_n=1/p$, any a priori bound $\norm{\cT_\alpha(\bff)}_{L^p}\le C\prod_n\norm{f_n}_{L^{p_n}}$ implies the same bound, with the same $C$, for the one-dimensional operators $S^\pm_\alpha(\bg)(y):=\pv\int\prod_ng_n(y\pm t^{\alpha_n})\,dt/t$. Consequently, for $N\ge3$, $\cT_N$ is unbounded whenever $p_n\in(1,\infty)$ and $3/p_1+1/p_2+1/p_3>4$, which occurs on open sets in every slice $1/N<p<1/2$.
\end{enumerate}
\end{mainthm}

In particular, Theorem~\ref{thm:B} gives \eqref{eq:flagship}. For $N=3$, it upgrades the range of Durcik, Fraccaroli and Roos~\cite[Theorem~1]{DFR26} to all of $\Delta_3$ and beyond. Part~(c) shows that the twisted paraproduct, which is bounded down to $p>1/N$ by Theorem~\ref{thm:A}, and $\cT_N$, which is not, genuinely separate below $p=1/2$; the counterexample is due to Guo, Li and Zhan~\cite{GLZ26}.

\subsection{Architecture}
Theorem~\ref{thm:A} is proved through a \emph{dyadic model} (Theorem~\ref{thm:dyadic}): a sum over scales $k$ of products in which coordinate $i$ is averaged at binary level $\lfloor\alpha_ik\rfloor$ and one coordinate $b$ carries a martingale difference. We bound this model by a stopping-time argument in the spirit of the isotropic proof of Durcik and Roos~\cite{DR26}: we truncate each averaging martingale at a threshold $\delta$, handle the stopped parts by variation bounds, and control the error parts through a positivity-preserving \emph{reflected-box recursion}. The new difficulty is that the coordinates refine at different rates: one step $k\to k+1$ refines coordinate $s$ by $\Delta\beta_{s,k}:=\lfloor\alpha_s(k+1)\rfloor-\lfloor\alpha_sk\rfloor$ binary generations. We handle this by splitting each such multiscale refinement into single-coordinate binary refinements and grouping scales into finitely many \emph{offset classes}, on each of which the recursion lives on a single staggered grid. The continuum operator is then expanded in Fourier modes of the symbol; each mode is compared with the dyadic model by random translation of the grids, and the decay of the Fourier coefficients needs only pure directional derivatives. A Calder\'on--Zygmund lowering argument and a Kolmogorov-type interpolation extend the mode bounds below $p=1$.

For Theorem~\ref{thm:B} we decompose each scale of $\cT_\alpha$ in Littlewood--Paley pieces in all $N$ coordinates. Frequency configurations in which all frequencies are low relative to the scale, or one coordinate dominates all others, are twisted paraproducts covered by Theorem~\ref{thm:A}. The remaining \emph{stationary} configurations, where the two largest frequencies are comparable, are handled by interpolating two estimates: an exponentially decaying $L^{m}\times\dots\times L^m\times L^\infty\times\dots\to L^1$ estimate from the polynomial smoothing theorem of Kosz, Mirek, Peluse, Wan and Wright~\cite{KMPWW24}, and a bound on the whole range, based on the shifted maximal estimates of Guo, Hickman, Lie and Roos~\cite{GHLR17}, which grows like $\kappa^{O(1)}2^{\kappa\max(0,1/p-1)}$ in the top frequency scale $\kappa$, hence only polynomially when $p\ge1$. Figure~\ref{fig:B} summarizes this decomposition.

\begin{figure}[h]
\centering
\begin{tikzpicture}[node distance=5mm and 6mm, box/.style={draw=black!60,rounded corners=2pt,align=center,font=\small,inner sep=3pt,text width=3.6cm}, >={Stealth[length=2mm]}]
\node[box] (T) {each scale of $\cT_\alpha$: Littlewood--Paley pieces $k\in\Z^N$};
\node[box,right=of T,yshift=10mm] (L) {all frequencies low, or one dominant (Proposition~\ref{prop:nonstat})};
\node[box,right=of T,yshift=-10mm] (S) {stationary:\\ two comparable\\ top frequencies};
\node[box,right=of L] (A) {Theorem~\ref{thm:A}\\ (twisted paraproduct)};
\node[box,right=of S] (I) {Propositions~\ref{prop:smoothing} and~\ref{prop:maximal}, interpolated};
\draw[->] (T) -- (L); \draw[->] (T) -- (S); \draw[->] (L) -- (A); \draw[->] (S) -- (I);
\end{tikzpicture}
\caption{Decomposition of $\cT_\alpha$ in the proof of Theorem~\ref{thm:B}.}\label{fig:B}
\end{figure}

\subsection{Obstructions to box-norm and warping approaches}
The approach of Durcik, Fraccaroli and Roos for $N=3$ controls the twisted paraproduct~\cite[Theorem~4]{DFR26} by Gaussian telescoping over the full $2^N$-vertex cube followed by Brascamp--Lieb box-norm inequalities. For general $N$ this needs $p_0,\dots,p_{N-1}>2^{N-1}$ and $p_N\ge2$ in the dual form, and the constraint $\sum_{i=0}^N1/p_i=1$ then has no solutions once $N\ge4$. The obstruction is real and not an artefact of the exponents: for the thin strip $H=\mathbf 1_{[0,\rho]\times[0,1]^{N-1}}$ the $2^N$-cube box norm is $\rho^{2^{-N+1}}$, much larger than $\norm{H}_{L^2}=\rho^{1/2}$, whereas the dyadic form tracks $\norm{H}_{L^2}$. Our recursion therefore never forms the full cube at once: it adds one reflected coordinate at a time and keeps every intermediate quantity nonnegative (Lemma~\ref{lem:positivity}). A second natural idea, reducing the anisotropic paraproduct to the isotropic one by the frequency change of variables $\xi_n\mapsto\operatorname{sgn}(\xi_n)\abs{\xi_n}^{1/\alpha_n}$, fails because nonaffine changes of frequency variables do not preserve $L^p$-bounded multipliers for $p\ne2$.

\section{The weighted dyadic model}\label{sec:dyadic}

Throughout this section $\alpha\in[1,\infty)^N$ is real and
\[
\beta_{i,k}:=\lfloor\alpha_ik\rfloor,\qquad \Delta\beta_{i,k}:=\beta_{i,k+1}-\beta_{i,k}\in\{\lfloor\alpha_i\rfloor,\lceil\alpha_i\rceil\},\qquad \bar A_i:=\lceil\alpha_i\rceil .
\]
Since $\alpha_i\ge1$, $k\mapsto\beta_{i,k}$ is strictly increasing with steps in $\{1,\dots,\bar A_i\}$. Let $\cD_{i,m}$ be the binary intervals of length $2^{-m}$ in coordinate $i$, and let $E^i_m$, $\Delta^i_m:=E^i_{m+1}-E^i_m$ and $M_if:=\sup_mE^i_m\abs f$ be the conditional expectation, martingale difference and dyadic maximal operator in coordinate $i$ with the other coordinates frozen. For $I\in\cD_{i,m}$ let $h_I:=\mathbf 1_{I_{\mathrm{left}}}-\mathbf 1_{I_{\mathrm{right}}}$ and $\langle g\rangle_I:=\abs I^{-1}\int_Ig$, so that $\Delta^i_mf=h_I\langle h_If\rangle_I$ on $I$.

\begin{theorem}\label{thm:dyadic}
Let $N\ge2$, $\alpha\in[1,\infty)^N$, $b\in[N]$, and $\vec t=(t_0,\dots,t_N)\in(0,1)^{N+1}$ with $\sum_it_i=1$. There is $C^{\mathrm{dyad}}_{N,\alpha,\vec t}<\infty$ such that for all integers $u<v$, all $c_k\in\C$ with $\abs{c_k}\le1$, and all $F_i\in L^{1/t_i}(\R^N)$,
\begin{equation}\label{eq:dyadic}
\abs{\Lambda^\alpha_b(\vec F)}:=\Big\lvert\sum_{k=u}^{v-1}c_k\int_{\R^N}F_0\,(E^b_{\beta_{b,k+1}}-E^b_{\beta_{b,k}})F_b\prod_{i\ne b,\,i\ge1}E^i_{\beta_{i,k}}F_i\Big\rvert\le C^{\mathrm{dyad}}_{N,\alpha,\vec t}\prod_{i=0}^N\norm{F_i}_{L^{1/t_i}}.
\end{equation}
\end{theorem}

For $\alpha=(1,\dots,1)$ this is the dyadic model of Durcik and Roos~\cite{DR26}; the point is uniformity in the multiscale schedule $\beta$.

\subsection{Reductions}\label{sec:reductions}
Telescoping over the binary steps between $\beta_{b,k}$ and $\beta_{b,k+1}$ gives $E^b_{\beta_{b,k+1}}-E^b_{\beta_{b,k}}=\sum_{r_0=0}^{\bar A_b-1}\mathbf 1_{\{r_0<\Delta\beta_{b,k}\}}\Delta^b_{\beta_{b,k}+r_0}$. Hence $\Lambda^\alpha_b=\sum_{r_0<\bar A_b}\Lambda^\alpha_{b,r_0}$, where $\Lambda^\alpha_{b,r_0}$ has $\Delta^b_{\beta_{b,k}+r_0}$ in place of the difference of expectations and coefficients $c_{k,r_0}:=c_k\mathbf 1_{\{r_0<\Delta\beta_{b,k}\}}$. On the scales where $c_{k,r_0}\ne0$, the levels $\beta_{b,k}+r_0$ lie in $[\beta_{b,k},\beta_{b,k+1}-1]$ and are strictly increasing in $k$.

Fix $u<v$, $b$, $r_0$. Let $\mathcal C=\mathcal C(\vec t)$ be the best constant in the restricted-type inequality
\begin{equation}\label{eq:restricted}
\abs{\Lambda^\alpha_{b,r_0}(F_0,\dots,F_N)}\le\mathcal C\prod_{i=0}^N\abs{A_i}^{t_i}\qquad(0\le F_i\le\mathbf 1_{A_i},\ c_k\in[-1,1]).
\end{equation}
Contractivity of $E^i_m$ and H\"older give the a priori bound $\mathcal C\le2(v-u)$; we prove $\mathcal C$ is bounded independently of $u,v$. Complex data cost a factor $2\cdot4^{N+1}$. With $a_i:=\abs{A_i}$ we write $H:=F_0$, $h:=a_0$, $W:=\prod_ia_i^{t_i}$ and $t_*:=\min_{i\ge1}t_i$.

\subsection{Pruning and masks}\label{sec:pruning}
In \S\S\ref{sec:pruning}--\ref{sec:recursion} we assume the \emph{small-tester regime}
\begin{equation}\label{eq:small}
h\le\min_{i\ge1}a_i,\qquad R:=\max_{i\ge1}a_i/h\ge1.
\end{equation}
In this regime $h\le hR^{t_*}\le W$, so errors of size $O(h)$ are affordable. Removing from each $F_i$ the points where $A_0$ is denser than $\varkappa h/a_i$ on some fibre interval ensures that the form vanishes wherever a density test fails (Lemma~\ref{lem:masks}(b)), so we may replace $H$ by the mask $H_Q$ below. The resulting density cap \eqref{eq:density} on $H_Q$ is what later cancels $a_i$ in the reflected-box recursion. Multiplying the density tests over all ancestors makes the mask $H_Q$ below decrease along the tree, so its total drop telescopes to at most $h$.

Fix $\varkappa>1$, let $U_i:=\{M_i\mathbf 1_{A_0}>\varkappa h/a_i\}$ and $G_i:=F_i\mathbf 1_{U_i^c}$. Fiberwise, $U_i$ is a union of maximal binary intervals, and integrating over $x_{\hat\imath}$ gives $\abs{U_i}\le a_i/\varkappa$. Replacing $F_i$ by $G_i$ one slot at a time and applying \eqref{eq:restricted} to each difference gives
\begin{equation}\label{eq:prune}
\abs{\Lambda^\alpha_{b,r_0}(H,F_1,\dots,F_N)-\Lambda^\alpha_{b,r_0}(H,G_1,\dots,G_N)}\le N\varkappa^{-t_*}\,\mathcal C\,W.
\end{equation}

Let $\cQ_k$ be the partition of $\R^N$ into boxes $Q=\prod_sI_s(Q)$ with $I_b(Q)\in\cD_{b,\beta_{b,k}+r_0}$ and $I_s(Q)\in\cD_{s,\beta_{s,k}}$ for $s\ne b$. Each step $k\to k+1$ refines coordinate $s$ by $\Delta\beta_{s,k}\ge1$ generations, so $\cQ_{k+1}$ refines $\cQ_k$ and each $Q\in\cQ_k$ has $2^{\sum_s\Delta\beta_{s,k}}$ children; write $\operatorname{par}(Q')$ for the parent and $Q_k(x)$ for the box containing $x$. For $Q\in\cQ_k$ with ancestors $Q_\ell\in\cQ_\ell$ ($u\le\ell\le k$) define the mask
\[
H_Q(x):=H(x)\prod_{\ell=u}^k\prod_{s=1}^N\mathbf 1\Big\{\frac1{\abs{I_s(Q_\ell)}}\int_{I_s(Q_\ell)}\mathbf 1_{A_0}(y_s,x_{\hat s})\,dy_s\le\frac{\varkappa h}{a_s}\Big\},\qquad x\in Q,
\]
and $H_{Q'}:=0$ for $Q'\in\cQ_v$.

\begin{lemma}\label{lem:masks}
\begin{enumerate}
\item The masks satisfy $0\le H_{Q'}\le H_{\operatorname{par}(Q')}\le H$ on $Q'$, and
\begin{equation}\label{eq:maskdrop}
\sum_{k=u}^{v-1}\sum_{Q'\in\cQ_{k+1}}\int_{Q'}\big(H_{\operatorname{par}(Q')}-H_{Q'}\big)\le h.
\end{equation}
\item If $x\in Q\in\cQ_k$ fails the test for some $(s,Q_\ell)$, then $G_s(z_s,x_{\hat s})=0$ for all $z_s\in I_s(Q)$; consequently $\Delta^b_{\beta_{b,k}+r_0}G_b(x)=0$ if $s=b$, and $E^s_{\beta_{s,k}}G_s(x)=0$ if $s\ne b$.
\item For $Q\in\cQ_k$, $s\in[N]$, and measurable $I\subseteq I_s(Q)$ of positive length,
\begin{equation}\label{eq:density}
\frac1{\abs I}\int_IH_Q(y_s,x_{\hat s})\,dy_s\le\frac{\abs{I_s(Q)}}{\abs I}\,\frac{\varkappa h}{a_s}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) follows since the products defining $H_{Q_k(x)}(x)$ only gain factors as $k$ grows, and the sum in \eqref{eq:maskdrop} telescopes pointwise to $H_{Q_u(x)}(x)\le H(x)$. In (b), a failed test at $(s,Q_\ell)$ places $I_s(Q)\subseteq I_s(Q_\ell)$ inside a dyadic interval of $U_s$ on the fibre through $x$. In (c), the $(s,Q)$ factor of $H_Q$ depends only on $x_{\hat s}$ and caps $\int_{I_s(Q)}H_Q(y_s,x_{\hat s})\,dy_s$ by $\abs{I_s(Q)}\varkappa h/a_s$.
\end{proof}

\subsection{Stopped martingales}\label{sec:stopped}
For $i\ne b$ put $u_i:=\beta_{i,u}$, $T_i:=\beta_{i,v}+\bar A_i(N+1)$ and $X^i_m:=E^i_mG_i$ for $u_i\le m\le T_i$; since $G_i\ge0$, zero is absorbing for $m\mapsto X^i_m(x)$. In coordinate $b$ let $Y_u:=0$ and $Y_{k+1}-Y_k:=c_{k,r_0}\Delta^b_{\beta_{b,k}+r_0}G_b$. By the monotonicity of the active levels, $(Y_k)$ is a martingale transform of $G_b$ in coordinate $b$, and Burkholder's inequality~\cite{Bur66,Bur84} gives, for $1<q<\infty$ and uniformly in $u,v,(c_k),\alpha$,
\begin{equation}\label{eq:burk}
\norm{Y_v}_{L^q}\le2(q^*-1)\,a_b^{1/q},\qquad q^*:=\max(q,q').
\end{equation}

The stopped path below records a martingale only when it has moved by at least $\delta$, so its total variation is controlled (Lemma~\ref{lem:variation}) while the error is pointwise at most $\delta$. The extra clause recording every jump of $X^i$ to zero guarantees that the error vanishes wherever $X^i$ does; without it the error could be nonzero at points where a failed ancestor test has already killed $X^i$, and we could not insert the masks $H_{Q_k}$ into the error terms. The threshold balances two costs: the stopped part loses $(\log_2\delta^{-1}+1)^NhR^{1/q}$ (Lemma~\ref{lem:coarse}), while the error part is $O(h+hR\delta^{2^{-N}})$ (see \eqref{eq:errorform}), and the choice $\delta\approx R^{-2^N}$ in \S\ref{sec:proofdyadic} makes both $O(W)$.

For a finite path $M=(M_m)_{m=u_0}^{t_0}$ and $\delta\in(0,1]$ define the \emph{$\delta$-stopped path} $Z^\delta(M)$ by $Z^\delta_{u_0}:=M_{u_0}$ and, for $m>u_0$, $Z^\delta_m:=M_m$ if $\abs{M_m-Z^\delta_{m-1}}\ge\delta$ (or, for $M=X^i$, if $M_m=0\ne Z^\delta_{m-1}$), and $Z^\delta_m:=Z^\delta_{m-1}$ otherwise. The error $e^\delta_m(M):=M_m-Z^\delta_m(M)$ satisfies
\begin{equation}\label{eq:stoperr}
\abs{e^\delta_m(M)}\le\delta,\qquad e^\delta_m(X^i)=0\ \text{wherever}\ X^i_m=0.
\end{equation}
The macro-clock path $\tilde Z^{i,\delta}_k:=Z^\delta_{\beta_{i,k}}(X^i)$ samples the binary path along the schedule, and the triangle inequality on the blocks $[\beta_{i,k},\beta_{i,k+1}]$ gives $\TV(\tilde Z^{i,\delta})\le\TV(Z^\delta(X^i))$, where $\TV$ denotes total variation. Subsampling therefore costs nothing; this is what makes real weights harmless at this stage.

\begin{lemma}\label{lem:variation}
Let $Z=Z^\delta(M)$ with $M=X^i$ \textup{(}and $a:=a_i$\textup{)} or $M=Y$ \textup{(}and $a:=a_b$\textup{)}. Uniformly in $u,v,\delta,(c_k),\alpha$,
\begin{equation}\label{eq:TV}
\norm{\delta\,\TV(Z)}_{L^q}\lesssim_qa^{1/q}\ (1\le q<\infty),\qquad\int\sum_m\abs{Z_{m+1}-Z_m}^2\lesssim a.
\end{equation}
Moreover, for $M=X^i$ write $e^\delta_{m+1}=e^\delta_m+p_{i,m}+h_Id_{i,m}$ on $I\in\cD_{i,m}$, with $p_{i,m},d_{i,m}$ constant on $I$ along the fibre. Then
\begin{equation}\label{eq:pd}
\abs{p_{i,m}}\le2\delta,\quad\abs{d_{i,m}}\le\delta,\quad\sum_m\norm{p_{i,m}}_{L^1}\lesssim\frac{a_i}\delta,\quad\sum_m\norm{d_{i,m}}_{L^2}^2\lesssim a_i.
\end{equation}
\end{lemma}

\begin{proof}
Let $u_0=\tau_0\le\dots\le\tau_J=t_0$ be the recording times of $Z$, padded by $t_0$, and $V:=\sum_j\abs{M_{\tau_{j+1}}-M_{\tau_j}}^2$. On each initial dyadic interval of the active coordinate, optional stopping makes $(M_{\tau_j})$ a martingale, and Burkholder's square-function inequality at exponent $2q$ gives $\norm V_{L^q(I)}\lesssim_q\norm{M_{t_0}}^2_{L^{2q}(I)}$ in normalized measure. Summing over $I$ and the frozen coordinates, using $\norm{X^i_{T_i}}^{2q}_{2q}\le a_i$ and \eqref{eq:burk}, gives $\norm V_{L^q}^q\lesssim_qa$, hence the square-jump bound.

A regular recorded jump of size $\sigma\ge\delta$ satisfies $\delta\sigma\le\sigma^2$. The absorbing jump to zero occurs at most once; if its size $\sigma_0$ is at least $\delta$ then $\delta\sigma_0\le\sigma_0^2\le V$; if $\sigma_0<\delta$ and a regular jump preceded it then $\delta\sigma_0<\delta^2\le V$; and if no regular jump preceded it then $\sigma_0=\abs{M_{u_0}}$. Hence $\delta\TV(Z)\le2V+\delta\abs{M_{u_0}}$. Finally $p_{i,m}=E^i_m(e^\delta_{m+1}-e^\delta_m)$ and $d_{i,m}=\langle h_Ie^\delta_{m+1}\rangle_I$, which gives the pointwise bounds, $\sum_m\norm{p_{i,m}}_1\le\norm{\TV(Z)}_1$, and $\abs{d_{i,m}}^2\le2E^i_m(\abs{X^i_{m+1}-X^i_m}^2+\abs{Z_{m+1}-Z_m}^2)$.
\end{proof}

\begin{lemma}\label{lem:coarse}
Let $L\ge0$ be an integer and $\delta:=2^{-L}$. For $1<q<\infty$, uniformly in $u,v,(c_k),\alpha$,
\begin{equation}
\Big\lvert\int H\sum_{k=u}^{v-1}\Big(\prod_{i\ne b}\tilde Z^{i,\delta}_k\Big)(Y_{k+1}-Y_k)\Big\rvert\lesssim_{N,q}(L+1)^N\,hR^{1/q}.
\end{equation}
\end{lemma}

\begin{proof}
Write $\tilde Z^{i,\delta}=\sum_{n=0}^L\tilde X^{i,[n]}$ with $\tilde X^{i,[0]}:=\tilde Z^{i,1}$ and $\tilde X^{i,[n]}:=\tilde Z^{i,2^{-n}}-\tilde Z^{i,2^{1-n}}$, and decompose $Z^\delta(Y)=\sum_{m=0}^LY^{[m]}$ likewise.

By \eqref{eq:stoperr} and \eqref{eq:TV}, $\sup_k\abs{\tilde X^{i,[n]}_k}\le3\cdot2^{-n}$, $\sup_k\abs{Y^{[m]}_k}\le3\cdot2^{-m}$ for $m\ge1$, and $\norm{\TV(\cdot^{[n]})}_q\lesssim_q2^na^{1/q}$; by H\"older on $A_0$, $\int H\,\TV(\cdot^{[n]})\lesssim_q2^nhR^{1/q}$.

For each of the $(L+1)^N$ index tuples $(m,(n_i)_{i\ne b})$: if $m\le\max_in_i$, the triangle inequality in $k$ applied to the variation of $Y^{[m]}$ gives $O(2^{m-\sum_in_i}hR^{1/q})\le O(hR^{1/q})$; if $m>\max_in_i$, summation by parts moves the variation onto the $\tilde X^{i,[n_i]}$ and gives the same bound. The remainder $Y-Z^\delta(Y)=e^\delta(Y)$ is handled by summation by parts against $\prod_i\tilde Z^{i,\delta}_k\in[0,1]$.
\end{proof}

\subsection{The reflected-box recursion}\label{sec:recursion}
Fix $\delta=2^{-L}\le1/2$ and a nonempty $D\subseteq[N]\setminus\{b\}$. For $i\ne b$ let $\Xi_{i,m}:=e^\delta_m(X^i)$ and $\sigma_i:=\delta$ if $i\in D$, and $\Xi_{i,m}:=X^i_m$ and $\sigma_i:=1$ otherwise. On $I\in\cD_{i,m}$ the children values are $\Xi_{i,I_{\mathrm{left/right}}}=\Xi_{i,I}+p_{i,I}\pm d_{i,I}$, with $p_{i,I}=0$ for $i\notin D$, $\abs{\Xi_{i,I}},\abs{d_{i,I}}\le\sigma_i$, $\abs{p_{i,I}}\le2\sigma_i$, and the summability bounds \eqref{eq:pd}. We shall prove
\begin{multline}\label{eq:errorform}
\abs{\Lambda_{b,r_0}(\Xi)}:=\Big\lvert\sum_{k=u}^{v-1}c_{k,r_0}\int H_{Q_k(x)}(x)\,\Delta^b_{\beta_{b,k}+r_0}G_b(x)\prod_{i\ne b}\Xi_{i,\beta_{i,k}}(x)\,dx\Big\rvert\\
\lesssim_{N,\alpha,\varkappa}h+hR\,\delta^{2^{-N}}.
\end{multline}

For $b\in J\subseteq[N]$ put $n:=2^{\abs J}$ and $\gamma:=\prod_{i\notin J}\sigma_i$. For a dyadic rectangle $V=\prod_sI_s\subseteq Q\in\cQ_k$, sample independently $x^0_j,x^1_j\in I_j$ ($j\in J$) and $x_i\in I_i$ ($i\notin J$) uniformly, let $x^\omega$ ($\omega\in\{0,1\}^J$) have coordinates $x^{\omega_j}_j$ and $x_i$, and define the \emph{reflected box form}
\[
B_J(V;Q):=\E\prod_{\omega\in\{0,1\}^J}\Big[H_Q(x^\omega)\prod_{i\notin J}\Xi_{i,I_i}(x^\omega)\Big].
\]
The mask box $Q$ is held fixed while $V$ shrinks; this keeps $B_J$ a square in each reflected coordinate (Lemma~\ref{lem:positivity}) and isolates every change of mask in the telescoping identity of Lemma~\ref{lem:telescoping}. Let $(S_s\Phi)(V;Q)$ be the average of $\Phi$ over the two children of $V$ in coordinate $s$, and $\partial_s:=S_s-I$.

\begin{lemma}\label{lem:positivity}
\begin{enumerate}
\item The $S_s$ commute, and $\prod_sS_s^{m_s}\Phi(V;Q)$ is the uniform average of $\Phi(V';Q)$ over the dyadic subrectangles $V'\subseteq V$ with side lengths $2^{-m_s}\abs{I_s(V)}$.
\item For $j\in J$, conditioning on all samples except $x^0_j,x^1_j$ produces a real function $C$ on $I_j$ with
\begin{equation}
B_J(V;Q)=\E_{\mathrm{other}}\langle C\rangle_{I_j}^2\ge0,\qquad\partial_jB_J(V;Q)=\E_{\mathrm{other}}\langle h_{I_j}C\rangle_{I_j}^2\ge0,
\end{equation}
and $\partial_s\prod_\ell S_\ell^{m_\ell}B_J\ge0$ for every $s\in J$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is immediate since distinct $S_s$ act on distinct coordinates with $Q$ fixed. For (b), independence of $x^0_j,x^1_j$ gives $\E[C(x^0_j)C(x^1_j)]=\langle C\rangle^2_{I_j}$, and $\tfrac12(\langle C\rangle^2_{I_{j,\mathrm{left}}}+\langle C\rangle^2_{I_{j,\mathrm{right}}})-\langle C\rangle^2_{I_j}=\langle h_{I_j}C\rangle^2_{I_j}$.
\end{proof}

\textit{Staggered grids.} Each induction step below splits one multiscale step $k\to k+1$ into single-coordinate binary refinements and then reflects one more coordinate. This shifts the binary levels relative to $Q_k$ by at most $\bar A_\ell$ in coordinate $\ell$ per reflected coordinate added, which is why the offsets range up to $\bar A_\ell(\abs J-1)$. For $J\ni b$ and an offset $\nu\in\Z^N$ with
\begin{equation}\label{eq:offset}
0\le\nu_\ell\le\bar A_\ell(\abs J-1)\qquad(\ell\in[N]),
\end{equation}
let $\cV_{k,\nu}$ be the partition into rectangles with $I_b\in\cD_{b,\beta_{b,k}+r_0+\nu_b}$ and $I_\ell\in\cD_{\ell,\beta_{\ell,k}+\nu_\ell}$ for $\ell\ne b$; each $V\in\cV_{k,\nu}$ lies in a unique $Q_k(V)\in\cQ_k$, and for $i\notin J$ the levels $\beta_{i,k}+\nu_i$ stay inside $[u_i,T_i-1]$. Define
\[
U(J):=\max_{\nu\text{ as in \eqref{eq:offset}},\ j\in J}\ \sum_{k=u}^{v-1}\sum_{V\in\cV_{k,\nu}}\abs V\,\partial_jB_J(V;Q_k(V)).
\]
At $J=\{b\}$ and $\nu=0$ we have $\cV_{k,0}=\cQ_k$, and orthogonality of the strictly increasing active martingale differences, $\sum_k\norm{\Delta^b_{\beta_{b,k}+r_0}G_b}_2^2\le a_b$, together with Cauchy--Schwarz gives
\begin{equation}\label{eq:CSstart}
\abs{\Lambda_{b,r_0}(\Xi)}\le\sqrt{a_b\,U(\{b\})}.
\end{equation}

\begin{lemma}\label{lem:telescoping}
For $b\in J$ and $\nu$ as in \eqref{eq:offset},
\begin{equation}\label{eq:telescope}
\sum_{k=u}^{v-1}\sum_{V\in\cV_{k,\nu}}\abs V\Big(\prod_{s=1}^NS_s^{\Delta\beta_{s,k}}-I\Big)B_J(V;Q_k(V))\le n\,h\,\gamma^n.
\end{equation}
\end{lemma}

\begin{proof}
The subrectangles of $V\in\cV_{k,\nu}$ with sides $2^{-\Delta\beta_{s,k}}\abs{I_s(V)}$ are exactly the elements of $\cV_{k+1,\nu}$ inside $V$, and their mask boxes have parent $Q_k(V)$. Hence the $\prod_sS_s^{\Delta\beta_{s,k}}$ term at scale $k$ equals $\sum_{V'\in\cV_{k+1,\nu}}\abs{V'}B_J(V';\operatorname{par}(Q_{k+1}(V')))$. Inserting $\pm B_J(V';Q_{k+1}(V'))$, the matched terms telescope to $-\sum_{\cV_{u,\nu}}\abs VB_J\le0$ (as $H_{Q_v}=0$ and $B_J\ge0$), while the mask-drop terms are bounded by $n\gamma^n$ times the left side of \eqref{eq:maskdrop}, since replacing one of the $n$ corner masks changes the product by at most $\gamma^n$ times the drop at that corner.
\end{proof}

\textit{Offset classes.} Fix $J\ni b$, $\nu$, and $j\in J$; order the coordinates with $j$ first and the rest increasingly. At each scale $k$ we expand $\prod_sS_s^{\Delta\beta_{s,k}}-I$ one binary step at a time in this order. The first step is $\partial_j$; every later step in a coordinate of $J$ is nonnegative by Lemma~\ref{lem:positivity}(b) and can be dropped, and \eqref{eq:telescope} bounds the full expansion. This gives
\begin{multline}\label{eq:recursion}
\sum_{k}\sum_{V\in\cV_{k,\nu}}\abs V\,\partial_jB_J\le nh\gamma^n\\
+\sum_{i\notin J}\sum_{r=0}^{\bar A_i-1}\Big\lvert\sum_{\substack{k:\,r<\Delta\beta_{i,k}}}\sum_{V\in\cV_{k,\nu}}\abs V\Big(\partial_iS_i^r\prod_{\ell\prec i}S_\ell^{\Delta\beta_{\ell,k}}B_J\Big)(V;Q_k(V))\Big\rvert .
\end{multline}
For fixed $(i,r)$ the shift vector $\mu(k)$, with $\mu_\ell=\Delta\beta_{\ell,k}$ for $\ell\prec i$, $\mu_i=r$, and $\mu_\ell=0$ otherwise, takes at most $2^{N-1}$ values, because each $\Delta\beta_{\ell,k}$ takes at most two. On each class $\{k:\mu(k)=\mu\}$ the shifted offset $\nu':=\nu+\mu$ is independent of $k$, satisfies \eqref{eq:offset} for $J\cup\{i\}$, and the levels $\beta_{i,k}+\nu'_i$ are strictly increasing in $k$; by Lemma~\ref{lem:positivity}(a) the summand becomes $\sum_{V'\in\cV_{k,\nu'}}\abs{V'}\partial_iB_J(V';Q_k(V'))$. This is the step where the weights enter: the recursion closes on finitely many staggered grids rather than on a single grid.

Expanding $\partial_iB_J$ on $V'$ through the child increments of $\Xi_i$ produces $3^n-1$ terms, indexed by which corners receive $p$, $d$, or nothing.

We first bound the terms with some $p$, or with no $p$ and at least two factors $d$. Since the levels $\beta_{i,k}+\nu'_i$ are distinct, \eqref{eq:pd} bounds their class sum by $O_N(a_i\sigma_i^{n-2}\prod_{\ell\notin J\cup\{i\}}\sigma_\ell^n)$. This generic bound is too weak at $J=\{b\}$ with $i\in D$: there $n=2$, and if $D=\{i\}$ it is $O(a_i)$ with no power of $\delta$, which through \eqref{eq:CSstart} would only give $\sqrt{a_ba_i}\approx hR$ instead of $h$. In that case we use the mask density instead. By \eqref{eq:density}, averaging the two mask factors over $x_b^{\omega_1}\in I_b(V')$ and over $y\in I_i(V')$ costs $2^{\bar A_b}\varkappa h/a_b$ and $2^{\bar A_i-1}\varkappa h/a_i$. The second factor cancels the $a_i$ in $\sum\norm{p_{i,m}}_1\lesssim a_i/\delta$ and in $\sum\norm{d_{i,m}}_2^2\lesssim a_i$, and the $1/\delta$ in the former is cancelled by the pointwise bound $\sigma_i=\delta$ on the other corner factor. This gives $O(2^{\bar A_b+\bar A_i}\varkappa^2h^2/a_b)$.

The remaining terms have no $p$ and exactly one $d$. Cauchy--Schwarz over the class, $\sum\norm{d_{i,m}}_2^2\lesssim a_i$, and the identity $\E_{\mathrm{outer}}\langle h_{I_i}C\rangle^2=\partial_iB_{J\cup\{i\}}\ge0$ give $O_N(\sigma_i^{n-1}\sqrt{a_iU(J\cup\{i\})})$; nonnegativity lets us enlarge the class sum to the full sum over $k$.

\textit{Downward induction.} Put $M_*:=hR=\max_ia_i$. For $J=[N]$ there is no $i\notin J$, so $U([N])\le nh\lesssim M_*$. Inserting the two bounds above into \eqref{eq:recursion} and inducting downward on $\abs J$ gives $U(J)\lesssim_{N,\alpha}M_*$ for all $J\ni b$. If $\abs J\ge2$ and $D\setminus J\ne\emptyset$, every term carries a power of $\delta$: $\gamma^n$ and the generic bound contain $\sigma_\ell=\delta$ for some $\ell\in D\setminus J$ (or $\sigma_i^{n-2}$ with $n\ge4$), and the single-$d$ bound either has $\sigma_i=\delta$ or inherits $\delta^{2^{-(N-\abs J-1)}}$ from $U(J\cup\{i\})$ under the square root. Hence $U(J)\lesssim M_*\delta^{2^{-(N-\abs J)}}$. At $J=\{b\}$, the terms with a $p$ or two factors $d$ contribute $O(h^2/a_b)$ for $i\in D$ and $O(M_*\delta^2)$ for $i\notin D$, and the single-$d$ terms contribute $O(M_*\delta^{2^{-(N-1)}})$, so
\[
U(\{b\})\lesssim_{N,\alpha,\varkappa}h^2/a_b+M_*\,\delta^{2^{-(N-1)}} .
\]
With \eqref{eq:CSstart} and $a_b\le M_*$ this gives $\abs{\Lambda_{b,r_0}(\Xi)}\lesssim h+M_*\delta^{2^{-N}}$, which is \eqref{eq:errorform}.

\subsection{Proof of Theorem~\ref{thm:dyadic}}\label{sec:proofdyadic}
\textit{Small testers.} Under \eqref{eq:small}, choose $L:=\max(1,\lceil2^N\log_2R\rceil)$, so $R\delta^{2^{-N}}\le1$. Expanding $\prod_{i\ne b}X^i_{\beta_{i,k}}$ as $\prod_{i\ne b}\tilde Z^{i,\delta}_k$ plus the signed sum over nonempty $D$ of terms with $e^\delta(X^i)$ in the slots $i\in D$, Lemma~\ref{lem:coarse} with $q:=2/t_*+1$ bounds the first term by $O(hR^{t_*})\le O(W)$. In every other term, Lemma~\ref{lem:masks}(b) and \eqref{eq:stoperr} allow us to replace $H$ by $H_{Q_k(x)}$ without changing the integrand, and \eqref{eq:errorform} gives $O(h)\le O(W)$. With \eqref{eq:prune},
\[
\abs{\Lambda^\alpha_{b,r_0}(H,\vec F)}\le\big(C_{N,\alpha,\varkappa,\vec t}+N\varkappa^{-t_*}\mathcal C\big)W .
\]

\textit{General sets.} When some $A_i$ is much smaller than $A_0$, the small-tester argument does not apply directly. We spread each such $F_i$ out to its maximal-interval averages, supported on a set of measure $\lesssim h$; this changes no conditional expectation $E^i_mF_i$ off that set. Precisely, fix $L_1>N$, let $S:=\{i:a_i<h/L_1\}$ and $V_i:=\{M_i\mathbf 1_{A_i}>L_1a_i/h\}$, so $\Omega:=\bigcup_{i\in S}V_i$ has $\abs\Omega\le(N/L_1)h$, and the part of $H$ on $\Omega$ contributes at most $(N/L_1)^{t_0}\mathcal CW$. For $i\in S$ we replace $F_i$ by the stopped average $\tilde F_i$ that equals $E^i_mF_i$ on the maximal intervals of $V_i$. Then $0\le\tilde F_i\le(2L_1a_i/h)\mathbf 1_{V_i}$, and all $E^i_m\tilde F_i$ agree with $E^i_mF_i$ off $V_i$, so the form on $H\mathbf 1_{\Omega^c}$ is unchanged. After renormalizing, the small-tester case applies at cost $(2L_1)^N$, and
\[
\mathcal C\le(2L_1)^NC_{N,\alpha,\varkappa,\vec t}+\big[(N/L_1)^{t_0}+(2L_1)^NN\varkappa^{-t_*}\big]\mathcal C .
\]
Choosing $L_1:=N4^{1/t_0}+1$ and then $\varkappa:=(4N(2L_1)^N)^{1/t_*}+1$, the bracket is at most $1/2$, and since $\mathcal C<\infty$ a priori we get a bound on $\mathcal C$ uniform in $u<v$ at every point of the open simplex.

\textit{Strong type.} Restricted-type bounds on an open simplex upgrade to strong type by the standard multilinear argument: perturb $\vec t$ to the $N+1$ nearby points $\vec s^{(j)}$ ($s^{(j)}_j=t_j-N\varepsilon$, $s^{(j)}_i=t_i+\varepsilon$), slice each $F_i$ at the dyadic levels of its decreasing rearrangement, and apply the restricted bound at $\vec s^{(j)}$ to the pieces where the $j$-th level is largest; the resulting sums are geometric in the level differences and H\"older in the remaining level. Summing over $r_0<\bar A_b$ proves \eqref{eq:dyadic}. \qed

\section{Twisted paraproducts: proof of Theorem~\ref{thm:A}}\label{sec:A}

\subsection{Set-up}
We first reduce to $\alpha\in[1,\infty)^N$ and write $\Gamma_N$ as a multiplier.

\begin{lemma}\label{lem:setup}
\begin{enumerate}
\item If \eqref{eq:MH} holds for $(\alpha,M)$, it holds for $\alpha':=\alpha/\alpha_{\min}\in[1,\infty)^N$ with constant $C_{N,\alpha,s}M$.
\item For Schwartz $\bff$, $(x,t)\mapsto\prod_nf_n(x+t_ne_n)$ is Schwartz on $\R^{2N}$, so $\Gamma_N(\bff)\in\cS(\R^N)$. If $\widehat K=\delta_0$, Gaussians $f_{n,\lambda}=e^{-\pi\abs{\lambda x}^2}$ give $\norm{\Gamma_N(\bff_\lambda)}_{L^{p,\infty}}/\prod_n\norm{f_{n,\lambda}}_{L^{p_n}}\asymp\lambda^{-N}\to\infty$ as $\lambda\to0$.
\item With $\widetilde m(\eta):=m(-\eta)$, which satisfies \eqref{eq:MH} with the same constants,
\begin{equation}\label{eq:multiplier}
\Gamma_N(\bff)(x)=\int_{(\R^N)^N}\widetilde m(\xi^1_1,\dots,\xi^N_N)\prod_{n=1}^N\widehat{f_n}(\xi^n)\,e^{2\pi ix\cdot(\xi^1+\dots+\xi^N)}\,d\xi^1\cdots d\xi^N .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a) let $c:=1/\alpha_{\min}$. If $c\ge1$, concavity of $u\mapsto u^{1/c}$ gives $\rho_\alpha^{1/c}\le\rho_{\alpha'}\le N^{1-1/c}\rho_\alpha^{1/c}$; if $c<1$, superadditivity gives $\rho_{\alpha'}\le\rho_\alpha^{1/c}$. Either way $\rho_\alpha^{-\alpha_jr}\lesssim\rho_{\alpha'}^{-\alpha'_jr}$. For (b), since $N\ge2$ each $\abs{x_j}$ and each $\abs{t_j}$ is controlled by $\max_n\abs{x+t_ne_n}$. For (c), the inverse Fourier transform of $t\mapsto\prod_nf_n(x+t_ne_n)$ at $\eta$ is $\prod_n\int\widehat{f_n}(-\eta_n,\xi^n_{\hat n})e^{2\pi ix\cdot(-\eta_ne_n+\xi^n_{\hat n})}d\xi^n_{\hat n}$, and we substitute $\xi^n_n:=-\eta_n$.
\end{proof}

The sign in \eqref{eq:multiplier} matters: the shift $x+t_ne_n$ pairs with $m(-\eta)$. For Theorem~\ref{thm:A}(a)--(b) we assume $\alpha\in[1,\infty)^N$ by Lemma~\ref{lem:setup}(a), since $\Gamma_N$ itself does not depend on $\alpha$.

\subsection{Cones}\label{sec:cones}
A radial cut-off $\rho(\xi)=(\sum_n\abs{\xi_n}^{2/\alpha_n})^{1/2}$ is not smooth on the coordinate hyperplanes when $2/\alpha_n\notin2\Z$, so we use products. Fix an even $\Phi_0\in C_c^\infty(\R)$, nonincreasing in $\abs u$, with $\mathbf 1_{[-1,1]}\le\Phi_0\le\mathbf 1_{[-3/2,3/2]}$. Put $\Phi(\eta):=\prod_n\Phi_0(\eta_n)$, $\Psi:=\Phi-\Phi\circ\delta^\alpha_1$, $\chi_b(u):=1-\Phi_0(2^{\alpha_b+1}u)$. On $\supp\Psi$ some coordinate $\eta_b$ is bounded below; the cut-off $\Theta_b$ below smoothly selects the first such $b$, so that slot $b$ carries a factor with Fourier support away from $0$, matching the martingale difference in slot $b$ of Theorem~\ref{thm:dyadic}. We set
\[
\Theta_b(\eta):=\Psi(\eta)\,\chi_b(\eta_b)\prod_{j<b}\big(1-\chi_j(\eta_j)\big).
\]

\begin{lemma}\label{lem:cones}
\begin{enumerate}
\item The cut-offs satisfy $0\le\Theta_b\le\Psi\le1$ and $\sum_b\Theta_b=\Psi$; moreover $\rho_\alpha\ge1/2$ on $\supp\Psi$, and $\sum_{k=u}^{v-1}\Psi(\delta^\alpha_{-k}\eta)\to1$ as $u\to-\infty$, $v\to\infty$ for $\eta\ne0$.
\item $\supp\Theta_b\subseteq\{\eta\in[-\tfrac32,\tfrac32]^N:\abs{\eta_b}\ge2^{-\alpha_b-1}\}$, where $\rho_\alpha\ge1/4$.
\item Under \eqref{eq:MH} of order $s$, $m_{b,k}:=\widetilde m(\delta^\alpha_k\,\cdot)\,\Theta_b$ satisfies $\sup_k\norm{\partial^r_{\eta_j}m_{b,k}}_\infty\lesssim M$ for $r\le s$, so its Fourier coefficients on $[-8,8]^N$ satisfy
\begin{equation}\label{eq:coeff}
\abs{c_{b,k,n}}\lesssim_{N,\alpha,s}M(1+\abs n_\infty)^{-s}\qquad(n\in\Z^N),
\end{equation}
and, with $\widehat{\phi_i}(\zeta):=\Phi_0(\zeta/2)$ for $i\ne b$, $\widehat{\psi_b}(\zeta):=\Phi_0(\zeta/2)-\Phi_0(2^{\alpha_b+2}\zeta)$, and translates $\psi_{b,n}:=\psi_b(\cdot+n/16)$, $\phi_{i,n}:=\phi_i(\cdot+n/16)$,
\begin{equation}\label{eq:modes}
m_{b,k}(\eta)=\sum_{n\in\Z^N}c_{b,k,n}\,\widehat{\psi_{b,n_b}}(\eta_b)\prod_{i\ne b}\widehat{\phi_{i,n_i}}(\eta_i).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
If $\Psi(\eta)\ne0$, then $2^{\alpha_{n_0}}\abs{\eta_{n_0}}>1$ for some $n_0$, so $\rho_\alpha(\eta)>1/2$ and $\chi_{n_0}(\eta_{n_0})=1$; this gives $\sum_b\Theta_b=\Psi$, and the rest of (a)--(b) is immediate. For (c), the Leibniz rule in the single variable $\eta_j$ involves only $\partial^r_{\xi_j}\widetilde m$, bounded on $\supp\Theta_b$ by $4^{\alpha_jr}M2^{-k\alpha_jr}$. For $n\ne0$ we integrate by parts $s$ times in a coordinate $j$ with $\abs{n_j}=\abs n_\infty$, which needs only pure derivatives. Multiplying the Fourier series by $\widehat{\psi_b}(\eta_b)\prod_{i\ne b}\widehat{\phi_i}(\eta_i)$, which equals $1$ on $\supp m_{b,k}$, gives \eqref{eq:modes}.
\end{proof}

\subsection{Translated kernels}
Two features of the continuum operator determine the form of the next lemma. For non-integer weights the continuum dilation $2^{\alpha_ik}$ and the binary scale $2^{\beta_{i,k}}$ differ by the factor $2^{\theta_{i,k}}$, $\theta_{i,k}:=\alpha_ik-\lfloor\alpha_ik\rfloor\in[0,1)$, so we compare with rescaled tents $\Upsilon^{[\theta]}$. The Fourier modes of the symbol are translated by $\tau=n/16$, and the bounds grow only logarithmically in $\abs\tau$, far below the polynomial decay $(1+\abs n_\infty)^{-s}$ of the coefficients \eqref{eq:coeff}, so the mode sum converges with $s=N+1$ pure derivatives.

Let $\Upsilon(y):=(1-\abs y)_+$ be the tent, $\widehat{\Upsilon}(\zeta)=(\sin\pi\zeta/\pi\zeta)^2$, and $\Upsilon^{[\theta]}(y):=2^{-\theta}\Upsilon(2^{-\theta}y)$ for $\theta\in[0,1)$. The tent arises as the average of binary conditional expectations over a random translation of the grid.

\begin{lemma}\label{lem:hormander}
Let $\alpha\ge1$, $\tau\in\R$, integers $u<v$, $i\in[N]$, and let $(g_k)_{u\le k<v}$ be either
\begin{itemize}
\item[\textup{(A)}] $g_k=\phi(\cdot+\tau)-\Upsilon^{[\theta_k]}$ with $\theta_k\in[0,1)$, $\phi\in\cS$, $\widehat\phi=1$ on $[-2,2]$ and $\supp\widehat\phi\subseteq[-3,3]$; or
\item[\textup{(B)}] $g_k=\eta_k(\cdot+\tau)$ with $\supp\widehat{\eta_k}\subseteq\{2^{-\alpha-2}\le\abs\zeta\le3\}$ and $C_*:=\sup_k(\norm{\widehat{\eta_k}}_\infty+\norm{\eta_k}_1+\norm{\eta_k'}_1+\norm{y\eta_k}_1)<\infty$.
\end{itemize}
Then, uniformly in $u,v,\theta_k,\alpha,\tau$ and signs $\varepsilon_k\in\{\pm1\}$, with implicit constants depending only on $\phi$ in Case \textup{(A)} and on $C_*$ in Case \textup{(B)},
\begin{equation}\label{eq:horm}
\sup_{\zeta\ne0}\sum_k\abs{\widehat{g_k}(2^{-\alpha k}\zeta)}+\sup_{h\ne0}\sum_k\int_{\abs y\ge2\abs h}\abs{(g_k)_{\alpha k}(y-h)-(g_k)_{\alpha k}(y)}\,dy\lesssim1+\log(2+\abs\tau),
\end{equation}
and with $K_\varepsilon:=\sum_k\varepsilon_k(g_k)_{\alpha k}$ and $\mathcal S_if:=(\sum_k\abs{f*_i(g_k)_{\alpha k}}^2)^{1/2}$, for all $f\in L^q(\R^N)$,
\begin{align}
\norm{f*_iK_\varepsilon}_{L^q}+\norm{\mathcal S_if}_{L^q}&\lesssim_q(1+\log(2+\abs\tau))\norm f_{L^q}\qquad(1<q<\infty),\label{eq:sqfn}\\
\norm{\mathcal S_if}_{L^{1,\infty}}&\lesssim(1+\log(2+\abs\tau))\norm f_{L^1}.\label{eq:weak11}
\end{align}
The bound on the second term of \eqref{eq:horm} holds for every family $g_k=F_k(\cdot+\tau)$ with $\sup_k(\norm{F_k}_1+\norm{F_k'}_1+\norm{yF_k}_1)<\infty$, without any Fourier support condition.
\end{lemma}

\begin{proof}
Let $z_k:=2^{-\alpha k}\abs\zeta$, so $z_{k+1}\le z_k/2$. In Case (B) at most five $k$ have $z_k\in[2^{-\alpha-2},3]$. In Case (A), $\widehat{g_k}(w)=(e^{2\pi i\tau w}-1)\widehat\phi(w)+(\widehat\phi(w)-\widehat{\Upsilon}(2^{\theta_k}w))$; for $z_k\le(1+\abs\tau)^{-1}$ both brackets are $O((1+\abs\tau)z_k)$ and sum geometrically, at most $1+\log_2(1+\abs\tau)$ indices have $(1+\abs\tau)^{-1}<z_k\le1$, and for $z_k>1$ the decay $\widehat{\Upsilon}(w)\le(\pi w)^{-2}$ sums.

For the H\"ormander sum put $w_k:=2^{\alpha k}h$. Since $\supp\Upsilon^{[\theta_k]}\subseteq[-2,2]$ and $\norm{(\Upsilon^{[\theta_k]})'}_1\le2$, the tents contribute $\le2\abs{w_k}$ for $\abs{w_k}\le2$, which sums geometrically, and nothing for $\abs{w_k}>2$, since then $\abs u\ge2\abs{w_k}>4$ and $\abs{u-w_k}\ge\abs{w_k}>2$. A translated Schwartz piece $F(\cdot+\tau)$ contributes $\le\abs{w_k}\norm{F'}_1$ for $\abs{w_k}\le1$, at most $2\norm F_1$ on the $O(\log(2+\abs\tau))$ indices with $1<\abs{w_k}\le2(1+\abs\tau)$, and $\le4\norm{yF}_1/\abs{w_k}$ beyond, since there both $\abs{u+\tau}$ and $\abs{u-w_k+\tau}$ exceed $\abs{w_k}/2$. This argument uses only $\norm F_1$, $\norm{F'}_1$ and $\norm{yF}_1$, which gives the final assertion, and proves \eqref{eq:horm}.

Then \eqref{eq:sqfn} follows from Plancherel and one-dimensional Calder\'on--Zygmund theory (for the square function via Khintchine's inequality), applied fibrewise. For \eqref{eq:weak11}, take the dyadic Calder\'on--Zygmund decomposition of $f$ at height $\lambda/B$, where $B$ is the bound in \eqref{eq:horm}: the good part is handled in $L^2$, and off the tripled intervals the vector-valued H\"ormander bound \eqref{eq:horm} (via $\ell^2\subseteq\ell^1$) controls the bad part in $L^1$.
\end{proof}

\subsection{Mode bounds in the Banach range}\label{sec:modes}
Fix $\alpha\in[1,\infty)^N$, $b\in[N]$, integers $u<v$, $n\in\Z^N$, $\abs{\tilde c_k}\le1$, and put $\theta_{i,k}:=\alpha_ik-\beta_{i,k}\in[0,1)$. The \emph{mode operator} and its tent version are
\begin{align*}
\widetilde S_{b,n}(\bff)&:=\sum_{k=u}^{v-1}\tilde c_k\,\big(f_b*_b(\psi_{b,n_b})_{\alpha_bk}\big)\prod_{i\ne b}\big(f_i*_i(\phi_{i,n_i})_{\alpha_ik}\big),\\
\widetilde S^{\mathrm{tent}}_{b,n}(\bff)&:=\sum_{k=u}^{v-1}\tilde c_k\,\big(f_b*_b(\psi_{b,n_b})_{\alpha_bk}\big)\prod_{i\ne b}\big(f_i*_i\Upsilon_{\beta_{i,k}}\big).
\end{align*}
Since $\Upsilon_{\beta_{i,k}}=(\Upsilon^{[\theta_{i,k}]})_{\alpha_ik}$, the difference of the $i$-th factors is $f_i*_i(g_{i,k})_{\alpha_ik}$ with $g_{i,k}:=\phi_{i,n_i}-\Upsilon^{[\theta_{i,k}]}$ of type (A), and
\begin{equation}\label{eq:supbound}
\sup_k\abs{f_i*_i(\phi_{i,n_i})_{\alpha_ik}}\le\MHL_if_i+\Big(\sum_k\abs{f_i*_i(g_{i,k})_{\alpha_ik}}^2\Big)^{1/2}.
\end{equation}

The dyadic model has a martingale difference $E_{\beta_{b,k+1}}-E_{\beta_{b,k}}$ in slot $b$, whose randomized symbol is a difference of tents. We must divide by that symbol on the support of $\widehat{\psi_b}$, so we need it to be nonvanishing there. At grid compression $\lambda=1/16$ this holds uniformly in the weight.

\begin{lemma}\label{lem:Dpos}
Let $\alpha_b\ge1$, let $\theta_{b,k}=\alpha_bk-\beta_{b,k}\in[0,1)$ and $\Delta\beta_{b,k}\in\{\lfloor\alpha_b\rfloor,\lceil\alpha_b\rceil\}$ be as in \S\ref{sec:modes} and Section~\ref{sec:dyadic}, let $\widehat{\psi_b}$ be as in Lemma~\ref{lem:cones}, and let $\lambda:=1/16$ and $D_{b,k}(z):=\widehat{\Upsilon}(\lambda2^{\theta_{b,k}-\Delta\beta_{b,k}}z)-\widehat{\Upsilon}(\lambda2^{\theta_{b,k}}z)$. For all $k\in\Z$ and $0<\abs z\le6$,
\[
D_{b,k}(z)\ge\tfrac{8}{27}\lambda^22^{2\theta_{b,k}}\big(1-2^{-2\Delta\beta_{b,k}}\big)\abs z^2\ge\abs z^2/1152 .
\]
Consequently $q_{b,k}:=\widehat{\psi_b}/D_{b,k}$ has all derivatives bounded uniformly in $k$ by constants depending only on $\alpha_b$ and $\psi_b$, and $v_{b,k}:=\mathcal F^{-1}q_{b,k}$ satisfies hypothesis \textup{(B)} of Lemma~\ref{lem:hormander}.
\end{lemma}

\begin{proof}
Let $g(t):=\sin t/t$. On $(0,3\pi/4]$ we have $-t^2g'(t)=\int_0^tu\sin u\,du>0$, so $g\ge g(3\pi/4)=2\sqrt2/(3\pi)$ and $-g'(t)\ge2\sqrt2t/(9\pi)$, whence $-(g^2)'(t)\ge16t/(27\pi^2)$. For $\abs z\le6$, the arguments $a:=\pi\lambda2^{\theta-\Delta\beta}\abs z\le b_*/2$ and $b_*:=\pi\lambda2^\theta\abs z$ lie in $(0,3\pi/4)$, so $D_{b,k}=g(a)^2-g(b_*)^2\ge\frac8{27\pi^2}(b_*^2-a^2)$. The derivatives of $D_{b,k}$ are bounded uniformly over the compact parameter set $(\theta,\Delta\beta)\in[0,1]\times\{\lfloor\alpha_b\rfloor,\lceil\alpha_b\rceil\}$.
\end{proof}

\begin{proposition}\label{prop:banach}
Let $\alpha\in[1,\infty)^N$ and $(p_1,\dots,p_N)\in\Delta_N$ with $1/p=\sum_j1/p_j$. Uniformly in $b\in[N]$, $u<v$, $\abs{\tilde c_k}\le1$ and $n\in\Z^N$, for all $\bff\in\prod_jL^{p_j}(\R^N)$,
\begin{equation}\label{eq:modeBanach}
\norm{\widetilde S_{b,n}(\bff)}_{L^p}\lesssim_{N,\alpha,\vec p}\big(1+\log(2+\abs n_\infty)\big)^N\prod_j\norm{f_j}_{L^{p_j}}.
\end{equation}
\end{proposition}

\begin{proof}
Enumerate $[N]\setminus\{b\}=\{i_1,\dots,i_{N-1}\}$. We first replace the factors $i_1,\dots,i_{N-1}$ by tents one at a time. The error in slot $i_m$ is a square function \eqref{eq:sqfn} of type (A) with $\tau=n_{i_m}/16$, paired by Cauchy--Schwarz in $k$ with the square function in slot $b$ (type (B)). The slots $i_r$ with $r<m$, already replaced by tents, are bounded by $\MHL_{i_r}f_{i_r}$, and the slots $i_r$ with $r>m$ by \eqref{eq:supbound}. H\"older then bounds $\norm{\widetilde S_{b,n}-\widetilde S^{\mathrm{tent}}_{b,n}}_{L^p}$ by the right side of \eqref{eq:modeBanach}.

For the tent version we use random grids. Draw independent shifts $\omega_i\sim\mathrm{Unif}[0,2^{-\beta_{i,u}})$ for $i\ne b$, $\omega_b\sim\mathrm{Unif}[0,\lambda2^{-\beta_{b,u}})$, and Rademacher signs $\varepsilon_k$. Because $2^{-\beta_{i,u}}$ is an integer multiple of every $2^{-\beta_{i,k}}$, $k\ge u$, the shifted expectations satisfy $\E_{\omega_i}E^{i,\omega_i}_{\beta_{i,k}}f=f*_i\Upsilon_{\beta_{i,k}}$; in slot $b$, with grid compressed by $\lambda$, the averaged difference has symbol $D_{b,k}(2^{-\alpha_bk}\xi_b)$. Let $v_{b,l,n_b}:=v_{b,l}(\cdot+n_b/16)$ and $F_{b,\varepsilon}:=\sum_l\varepsilon_l\,f_b*_b(v_{b,l,n_b})_{\alpha_bl}$, so that $\norm{F_{b,\varepsilon}}_{L^{p_b}}\lesssim(1+\log(2+\abs{n_b}))\norm{f_b}_{L^{p_b}}$ by Lemmas~\ref{lem:hormander} and~\ref{lem:Dpos}.

After the affine change of variables that undoes the shifts and the compression, Theorem~\ref{thm:dyadic} applies to
\[
\sum_k\tilde c_k\varepsilon_k\int F_0\,\big(E^{b,\lambda,\omega_b}_{\beta_{b,k+1}}-E^{b,\lambda,\omega_b}_{\beta_{b,k}}\big)F_{b,\varepsilon}\prod_{i\ne b}E^{i,\omega_i}_{\beta_{i,k}}f_i
\]
uniformly in $(\vec\omega,\varepsilon)$. Taking $\E_\varepsilon\E_{\vec\omega}$, using $\E[\varepsilon_k\varepsilon_l]=\delta_{kl}$ and $D_{b,k}(2^{-\alpha_bk}\cdot)\,\mathcal F[(v_{b,k,n_b})_{\alpha_bk}]=\mathcal F[(\psi_{b,n_b})_{\alpha_bk}]$, recovers $\int F_0\,\widetilde S^{\mathrm{tent}}_{b,n}(\bff)$, and duality gives \eqref{eq:modeBanach}.
\end{proof}

\subsection{Below the Banach range}
For $p\le1$ the dual exponent $t_0=1-1/p$ of Theorem~\ref{thm:dyadic} leaves the open simplex (for $p<1$, $L^p$ has no useful dual at all), so neither the random-grid comparison nor the rearrangement slicing applies directly. We first lower one coordinate at a time to $L^1$ by a fibrewise Calder\'on--Zygmund decomposition (Lemma~\ref{lem:lowering}), which gives weak-type bounds at all $2^N$ vertices of a box of exponents with $1/r\le N$. We then raise $\abs{T(\vec F)}$ to the power $q_0:=1/(2N)\le r/2$. This makes $\abs{T(\vec F)}^{q_0}$ locally integrable by Kolmogorov's inequality and turns the target into the Banach space $L^{p/q_0}$ with $p/q_0>2$, where the slicing argument of Theorem~\ref{thm:dyadic} applies. On the $L^1$ boundary we sum the modes using the $r$-normability of $L^{p,\infty}$ for $r<p$.

\begin{lemma}\label{lem:lowering}
Let $\alpha\in[1,\infty)^N$, $b,m\in[N]$, $u<v$, $\abs{\tilde c_k}\le1$, $n\in\Z^N$, and let $p_1,\dots,p_N\in[1,\infty)$ with $p_m>1$, $1/p_{\mathrm{prev}}:=\sum_j1/p_j$ and $1/s:=1+\sum_{j\ne m}1/p_j$. Suppose $\norm{\widetilde S_{b,n}(\mathbf h)}_{L^{p_{\mathrm{prev}},\infty}}\le B_{\mathrm{prev}}\prod_j\norm{h_j}_{L^{p_j}}$ for all $\mathbf h\in(L^1\cap L^\infty)^N$. Then for all $\bff\in(L^1\cap L^\infty)^N$,
\begin{equation}
\norm{\widetilde S_{b,n}(\bff)}_{L^{s,\infty}}\lesssim_{N,\vec p}\Big(B_{\mathrm{prev}}+C_{N,\alpha,\vec p}\big(1+\log(2+\abs n_\infty)\big)^N\Big)\norm{f_m}_{L^1}\prod_{j\ne m}\norm{f_j}_{L^{p_j}} .
\end{equation}
\end{lemma}

\begin{proof}
Normalize $\norm{f_j}_{p_j}=1$ for $j\ne m$ and assume $\norm{f_m}_1>0$ (otherwise both sides vanish), enlarging $B_{\mathrm{prev}}>0$ if needed. Fix $\lambda>0$, set $\gamma:=(\lambda/B_{\mathrm{prev}})^s\norm{f_m}_1^{1-s}$, and decompose $f_m$ fibrewise in coordinate $m$ at height $\gamma$: $f_m=g_m+\sum_Q\mathfrak b_Q$ with $\norm{g_m}_\infty\le2\gamma$, $\norm{g_m}_1\le\norm{f_m}_1$, and mean-zero pieces $\mathfrak b_Q$ supported on the maximal dyadic intervals $Q=Q(x_{\hat m})$ of $\{M_mf_m>\gamma\}$ in coordinate $m$. Define the exceptional set
\[
\widetilde\Omega:=\Bigl\{(x_m,x_{\hat m})\in\R^N:x_m\in\bigcup_{Q=Q(x_{\hat m})}3Q\Bigr\},
\]
where $3Q$ denotes the concentric triple of $Q$; it is jointly measurable and has measure $\abs{\widetilde\Omega}\le3\gamma^{-1}\norm{f_m}_1=3(B_{\mathrm{prev}}\norm{f_m}_1/\lambda)^s$.

Since $1/s-1/p_{\mathrm{prev}}=1/p_m'$, the hypothesis applied with $g_m$ and $\norm{g_m}^{p_m}_{p_m}\le(2\gamma)^{p_m-1}\norm{f_m}_1$ gives $\abs{\{\abs{\widetilde S(\dots,g_m,\dots)}>\lambda/2\}}\lesssim(B_{\mathrm{prev}}\norm{f_m}_1/\lambda)^s$.

For the bad part on $\R^N\setminus\widetilde\Omega$, let $\eta_{m,k}:=(\psi_{b,n_b})_{\alpha_bk}$ if $m=b$ and $\eta_{m,k}:=(\phi_{m,n_m})_{\alpha_mk}$ if $m\ne b$, and define the nonnegative functions
\[
\Phi_m:=\mathbf 1_{\R^N\setminus\widetilde\Omega}\sum_k\Big\lvert\Big(\sum_Q\mathfrak b_Q\Big)*_m\eta_{m,k}\Big\rvert,\qquad\Phi_b:=\Big(\sum_k\abs{f_b*_b(\psi_{b,n_b})_{\alpha_bk}}^2\Big)^{1/2}\ (b\ne m),
\]
and, for $j\notin\{b,m\}$, we let $\Phi_j$ be the right side of \eqref{eq:supbound}. Pointwise on $\R^N\setminus\widetilde\Omega$,
\[
\Big\lvert\widetilde S\Big(\dots,\sum_Q\mathfrak b_Q,\dots\Big)\Big\rvert\le\Phi_m\prod_{j\ne m}\Phi_j .
\]
Because $\Phi_m$ is restricted to $\R^N\setminus\widetilde\Omega$ and the kernels $\eta_{m,k}$ are translated Schwartz functions, the final assertion of Lemma~\ref{lem:hormander} and the cancellation of the pieces $\mathfrak b_Q$ give $\norm{\Phi_m}_{L^{1,\infty}}\le\norm{\Phi_m}_{L^1}\lesssim(1+\log(2+\abs{n_m}))\norm{f_m}_1$. Estimates \eqref{eq:sqfn}--\eqref{eq:weak11} bound the other $\Phi_j$ in $L^{p_j,\infty}$, and the weak-type H\"older inequality
\[
\Big\lVert\prod_j\Phi_j\Big\rVert_{L^{s,\infty}}\le N^{1/s}\prod_j\norm{\Phi_j}_{L^{q_j,\infty}}\qquad\Big(\frac1s=\sum_j\frac1{q_j}\Big)
\]
concludes.
\end{proof}

\begin{proposition}\label{prop:quasi}
Let $\alpha\in[1,\infty)^N$ and $L_n:=(1+\log(2+\abs n_\infty))^N$. Uniformly in $b\in[N]$, $u<v$, $\abs{\tilde c_k}\le1$ and $n\in\Z^N$, and with $1/p=\sum_j1/p_j$ and $\bff\in\prod_jL^{p_j}(\R^N)$:
\begin{enumerate}
\item for $p_j\in(1,\infty)$, $\norm{\widetilde S_{b,n}(\bff)}_{L^p}\lesssim_{N,\alpha,\vec p}L_n\prod_j\norm{f_j}_{L^{p_j}}$;
\item for $p_j\in[1,\infty)$ with $\min_jp_j=1$, $\norm{\widetilde S_{b,n}(\bff)}_{L^{p,\infty}}\lesssim_{N,\alpha,\vec p}L_n\prod_j\norm{f_j}_{L^{p_j}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $T:=\widetilde S_{b,n}$. Given $p_j\in(1,\infty)$, set $q_j:=\max(2p_j,2N)$, so $\vec q\in\Delta_N$. For $S\subseteq[N]$ let $\vec u^{(S)}$ be the vertex of the box $\mathcal B:=\prod_i[1/q_i,1]$ with $u^{(S)}_i:=1$ for $i\in S$ and $u^{(S)}_i:=1/q_i$ otherwise, and let $1/r_S:=\sum_iu^{(S)}_i$. Starting from Proposition~\ref{prop:banach} at $\vec q$ and applying Lemma~\ref{lem:lowering} coordinate by coordinate, we obtain the weak-type bound at every vertex $\vec u^{(S)}$ with constant $B_0\lesssim L_n$.

For indicator data $\abs{F_i}\le\mathbf 1_{A_i}$ and a point $\vec u=\sum_S\vartheta_S\vec u^{(S)}$ of $\mathcal B$ with convex weights $\vartheta_S$, put $1/r:=\sum_iu_i$. Raising the vertex inequalities $\lambda\abs{\{\abs{T(\vec F)}>\lambda\}}^{1/r_S}\le B_0\prod_i\abs{A_i}^{u^{(S)}_i}$ to the powers $\vartheta_S$ and multiplying gives the restricted weak-type bound at $\vec u$.

Next, let $q_0:=1/(2N)$. For $\vec u\in\mathcal B$ we have $1/r\le N$, so a layer-cake computation gives
\[
\int\abs{F_0}\,\abs{T(\vec F)}^{q_0}\le2B_0^{q_0}\abs{A_0}^{1-q_0/r}\prod_i\abs{A_i}^{q_0u_i}.
\]
This is a restricted-type estimate for the form $(F_0,\dots,F_N)\mapsto\int F_0\abs{T(\vec F)}^{q_0}$ at $t_0:=1-q_0/p$ and $t_i:=q_0/p_i$; these lie in the open simplex, and small perturbations keep $(t_i/q_0)_i$ in $\mathcal B$. The rearrangement-slicing argument of Theorem~\ref{thm:dyadic} applies verbatim, using $q_0$-subadditivity of $\abs{\cdot}^{q_0}$ in place of linearity. Duality in the Banach space $L^{p/q_0}$ ($p/q_0>2$) then gives (a). For (b), raise the exponents $p_j=1$ to $2$, apply (a), and lower them back to $1$ with Lemma~\ref{lem:lowering}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}(a)--(b)}
Let $s=s(N,p)$, so $s\min(p,1)>N$. Truncate the symbol as $\widetilde m_R:=\widetilde m\sum_{k=-R}^{R-1}\Psi(\delta^\alpha_{-k}\,\cdot)=\sum_b\sum_k\widetilde m\,\Theta_b(\delta^\alpha_{-k}\,\cdot)$. By \eqref{eq:modes}, the corresponding operator is $\sum_{b,n}$ of mode operators $\widetilde S_{b,n}$ with coefficients $\tilde c_k=c_{b,k,n}/\sup_k\abs{c_{b,k,n}}$ and amplitudes $\lesssim M(1+\abs n_\infty)^{-s}$ by \eqref{eq:coeff}. In case (a) let $r:=\min(p,1)$; the $r$-triangle inequality and Proposition~\ref{prop:quasi}(a) give
\[
\norm{T_{\widetilde m_R}(\bff)}^r_{L^p}\lesssim M^r\Big(1+\sum_{L\ge1}L^{N-1-sr}(1+\log(2+L))^{Nr}\Big)\prod_j\norm{f_j}^r_{L^{p_j}},
\]
which is finite since $sr>N$. In case (b) we use Proposition~\ref{prop:quasi}(b) and the $r$-normability of $L^{p,\infty}$, $\norm{\sum_jG_j}^r_{L^{p,\infty}}\le\frac p{p-r}\sum_j\norm{G_j}^r_{L^{p,\infty}}$ for $0<r<p\le1$, with $r:=\frac12(p+N/s)\in(N/s,p)$. For Schwartz $\bff$, \eqref{eq:multiplier}, $\abs{\widetilde m_R}\le M$ and dominated convergence give $T_{\widetilde m_R}(\bff)\to\Gamma_N(\bff)$ pointwise, and Fatou's lemma (or lower semicontinuity of distribution functions) yields the bounds. Density extends $\Gamma_N$ to $\prod_nL^{p_n}$. \qed

\subsection{Proof of Theorem~\ref{thm:A}(c)}
We now work with the original $\alpha\in(0,\infty)^N$ and $s\ge N+1$. With $\Phi_0$, $\Phi$ and $\Psi$ as in \S\ref{sec:cones} (valid since $2^{\alpha_n}>1$), set $m_k:=m(\delta^\alpha_k\,\cdot)\Psi$, $\kappa_k:=\mathcal F^{-1}m_k$, and $K_k(t):=2^{k\bar\alpha}\kappa_k(\delta^\alpha_kt)$. Integrating by parts up to $N+1$ times in a coordinate with $\abs{y_j}=\abs y_\infty$ (pure derivatives only) gives
\begin{equation}\label{eq:kernel}
\abs{\kappa_k(y)}+\abs{\nabla\kappa_k(y)}\lesssim_{N,\alpha}M(1+\abs y_\infty)^{-(N+1)} .
\end{equation}
Since $(1+\abs y_\infty)^{-(N+1)}\le(1+\abs y_\infty)^{-1/2}\prod_n(1+\abs{y_n})^{-1-1/(2N)}$, every such kernel, restricted to $\{\abs{\delta^\alpha_kt}_\infty\ge R_0\}$, is dominated in the twisted pairing by $(4N)^N(1+R_0)^{-1/2}\prod_n\MHL_nf_n$. Summing over $k$ shows that $K_{\mathrm{loc}}:=\sum_kK_k$ converges in $L^1$ on every annulus $\{a<\rho^*_\alpha<b\}$, and it agrees with $K$ away from $0$. On $\{\rho^*_\alpha<R\}$ the coarse scales satisfy
\[
\int_{\rho^*_\alpha<R}\abs{K_k(t)}\prod_n\abs{f_n(x+t_ne_n)}\,dt\lesssim M(2^kR)^{\bar\alpha}\prod_n\MHL_nf_n(x),
\]
since $\abs{K_k}\lesssim M2^{k\bar\alpha}$ and $\abs{t_n}<R^{\alpha_n}$ there. Together with the decaying bound at the fine scales, this gives absolute convergence of $\Gamma_{N;\varepsilon,R}(\bff)(x)$ wherever $\prod_n\MHL_nf_n(x)<\infty$, hence almost everywhere.

Fix $\varphi\in C_c^\infty((-\frac12,\frac12)^N)$ with $\int\varphi=1$, let $\varphi^{(r)}:=r^{-\bar\alpha}\varphi(D^\alpha_{1/r}\,\cdot)$, and split
\[
K_{\mathrm{loc}}\mathbf 1_{\{\varepsilon<\rho^*_\alpha\le R\}}=K^\sharp_{\varepsilon,R}+E^{(\varepsilon)}-E^{(R)},\qquad\mathcal F[K^\sharp_{\varepsilon,R}]=m\big(\widehat\varphi(D^\alpha_\varepsilon\,\cdot)-\widehat\varphi(D^\alpha_R\,\cdot)\big),
\]
where $E^{(r)}:=\sum_kE^{(r)}_k$ with $E^{(r)}_k:=K_k\mathbf 1_{\{\rho^*_\alpha>r\}}-K_k*\varphi^{(r)}$. Let $\Gamma^\sharp_{\varepsilon,R}$ denote the twisted paraproduct with kernel $K^\sharp_{\varepsilon,R}$. Its symbol satisfies \eqref{eq:MH} uniformly in $(\varepsilon,R)$, because $\rho_\alpha(z)^{\alpha_j\ell}\abs{\partial^\ell_{z_j}\widehat\varphi(z)}$ is bounded.

For $E^{(r)}$ we separate scales. At fine scales $2^kr>1$, both pieces are small: the truncated kernel lives where $\abs{\delta^\alpha_kt}_\infty\gtrsim(2^kr)^{\alpha_{\min}}$, and $\widehat\varphi(D^\alpha_{2^kr}\,\cdot)$ decays on $\supp m_k$. At coarse scales $2^kr\le1$, we write $E^{(r)}_k=(K_k-K_k*\varphi^{(r)})-K_k\mathbf 1_{\{\rho^*_\alpha\le r\}}$; the first term is $O(M(2^kr)^{\alpha_{\min}})$ times the profile in \eqref{eq:kernel} by the mean value theorem, and the second sums to $O(Mr^{-\bar\alpha})$ on the box $\prod_n\{\abs{t_n}\le r^{\alpha_n}\}$.

Summing over $k$, we get $\sup_r\norm{E^{(r)}}_{L^1}\lesssim M$ and $\sup_r\abs{T_{E^{(r)}}(\bff)}\lesssim M\prod_n\MHL_nf_n$. Part (a) applied to $\Gamma^\sharp_{\varepsilon,R}$ and H\"older for $E^{(\varepsilon)},E^{(R)}$ give the uniform truncation bound.

For convergence, set $e(r):=\int E^{(r)}$; since $\int K^\sharp_{\varepsilon,1}=0$, we get $e(\varepsilon)-e(1)=\int_{\varepsilon<\rho^*_\alpha\le1}K_{\mathrm{loc}}$. For Schwartz $\bff$: $\Gamma^\sharp_{\varepsilon,R}(\bff)\to\Gamma_N(\bff)$ by dominated convergence on the Fourier side; $T_{E^{(R)}}(\bff)\to0$ by splitting $k$ at $2^kR\gtrless R^{1/2}$; and $T_{E^{(\varepsilon)}}(\bff)-e(\varepsilon)\prod_nf_n\to0$ by splitting $t$ at $\rho^*_\alpha(t)=\varepsilon^{1/2}$ and using smoothness of $\prod_nf_n(x+t_ne_n)$ in $t$. The maximal majorant gives convergence in $L^p$, and the uniform bound extends it to $\prod_nL^{p_n}$.

The correction $e(\varepsilon)$ cannot be dropped in general: $K(t)=\norm t_\alpha^{-\bar\alpha-i\gamma}$ with $\gamma\ne0$ sufficiently small and $\norm{\cdot}_\alpha$ a smooth $D^\alpha$-homogeneous norm satisfies \eqref{eq:MH} to all orders, while in $D^\alpha$-polar coordinates $\int_{\varepsilon<\rho^*_\alpha\le1}K$ equals $(1-\varepsilon^{-i\gamma})/(-i\gamma)$ times an angular integral that is nonzero for small $\gamma$ by continuity at $\gamma=0$, so it oscillates as $\varepsilon\to0$. \qed

\section{Curved simplex Hilbert transforms: proof of Theorem~\ref{thm:B}}\label{sec:B}

Fix $N\ge2$ and pairwise distinct $\alpha\in\Z^N_{>0}$, so $\alpha_{\max}\ge N\ge2$. Fix an even $\varphi\in C_c^\infty$, nonincreasing in $\abs\zeta$, with $\mathbf 1_{[-1,1]}\le\varphi\le\mathbf 1_{[-2,2]}$, put $\psi:=\varphi-\varphi(2\,\cdot)$, and fix an even $\widetilde\psi\in C_c^\infty$ with $\mathbf 1_{\{1/2\le\abs\zeta\le2\}}\le\widetilde\psi\le\mathbf 1_{\{1/4\le\abs\zeta\le4\}}$, so $\widetilde\psi\psi=\psi$. (The lower support condition in~\cite[\S2.1]{DFR26} is stated with $\abs\zeta\le1$, which does not give $\widetilde\psi\psi=\psi$; the version above does.) Let $\Delta^{(n)}_m$, $\widetilde\Delta^{(n)}_m$ and $S^{(n)}_m$ be the Fourier multipliers $\psi(2^{-m}\xi_n)$, $\widetilde\psi(2^{-m}\xi_n)$ and $\varphi(2^{-m}\xi_n)$ in coordinate $n$, and
\[
T_j(\bff)(x):=\int\psi(2^jt)\prod_nf_n(x+t^{\alpha_n}e_n)\,\frac{dt}t,\qquad T_G:=\sum_{j\in G}T_j\quad(G\subseteq\Z\text{ finite}).
\]
With $D_\lambda:=D^\alpha_\lambda$ and $(D_\lambda f)(x):=f(D_\lambda x)$ we have $T_j(\bff)=D_{2^j}T_0(D_{2^{-j}}f_1,\dots,D_{2^{-j}}f_N)$.

\begin{proposition}\label{prop:pv}
For Schwartz $\bff$ the principal value $\cT_\alpha(\bff)(x)$ exists for every $x$, and $\sum_{j=-J_1}^{J_2}T_j(\bff)\to\cT_\alpha(\bff)$ in $L^p$ for every $p\in(0,\infty]$. For every $j$ and $p\in(0,\infty)$,
\begin{equation}\label{eq:LP}
T_j(\bff)=\sum_{k\in\Z^N}T_j\big(\Delta^{(1)}_{\alpha_1j+k_1}f_1,\dots,\Delta^{(N)}_{\alpha_Nj+k_N}f_N\big)
\end{equation}
converges absolutely in $\norm\cdot_{L^p}^{\min(1,p)}$.
\end{proposition}

\begin{proof}
Let $F(x,t):=\prod_nf_n(x+t^{\alpha_n}e_n)$. Since $N\ge2$, every $\abs{x_m}$ and $\abs t^{\alpha_{\max}}$ are controlled by two of the arguments, so $\abs F\lesssim_P(1+\abs x+\abs t^{\alpha_{\max}})^{-2P}$ and $\sup_{\abs t\le2}\abs{\partial_tF}\lesssim_P(1+\abs x)^{-2P}$ for every $P$. The odd cancellation $\int_{\varepsilon<\abs t\le1}F(x,0)\,dt/t=0$ gives existence and the tail bound $C(2^{-J_2}+2^{-\alpha_{\max}J_1})(1+\abs x)^{-P}$.

For \eqref{eq:LP} we use the partial weights $w_r(x):=1+\abs{x_{\hat r}}_\infty$, which are invariant under shifts and convolutions in $x_r$. Since $\max_r\abs{x_{\hat r}}_\infty=\abs x_\infty$, we get $\abs{T_j(\bg)(x)}\lesssim(1+\abs x_\infty)^{-P}\prod_r\norm{w_r^Pg_r}_\infty$. Moreover $\norm{w_r^P\Delta^{(r)}_mf_r}_\infty\lesssim2^{-\abs m}$, using $\partial_{x_r}f_r$ for $m\ge0$ and $\norm{(\widecheck\psi)_m}_\infty\lesssim2^m$ for $m<0$, where $(\widecheck\psi)_m=\mathcal F^{-1}[\psi(2^{-m}\cdot)]$.
\end{proof}

\subsection{Frequency trichotomy}
Let $C_0:=3\alpha_{\max}+10+\lceil\log_2N\rceil$ and let $k^{(1)}\ge k^{(2)}\ge\cdots$ be the decreasing rearrangement of $k\in\Z^N$. We split $\Z^N$ into
\[
\mathfrak F_{\mathrm L}:=\{k^{(1)}\le C_0\},\qquad\mathfrak F_{\mathrm{ML},n_*}:=\{k_{n_*}>C_0,\ k_n\le k_{n_*}-C_0-1\ \forall n\ne n_*\},
\]
and, for $A\subseteq[N]$ with $\abs A\ge2$, the sets $\mathfrak F_{\stat,A}\times\Z_{\le0}^{A^c}$ with $\mathfrak F_{\stat,A}:=\{k_A\in\Z^A_{>0}:k_A^{(1)}>C_0,\ k_A^{(1)}-k_A^{(2)}\le C_0\}$. The threshold $C_0$ (rather than $0$) in $\mathfrak F_{\mathrm L}$ matters: if $k^{(1)}>C_0$ and $k^{(1)}-k^{(2)}\le C_0$, then $k^{(2)}\ge1$, so at least two coordinates are positive. With the naive threshold, $k=(5,-10,-200,-200)$ would be stationary with only one positive entry. Accordingly,
\begin{equation}\label{eq:trichotomy}
T_G(\bff)=T^{\mathrm L}_G(\bff)+\sum_{n_*}T^{\mathrm{ML},n_*}_G(\bff)+\sum_{\abs A\ge2}\sum_{k_A\in\mathfrak F_{\stat,A}}T^{(k_A,A)}_G(\bff),
\end{equation}
where
\[
T^{(k_A,A)}_G:=\sum_{j\in G}T_j\big((\Delta^{(a)}_{\alpha_aj+k_a}f_a)_{a\in A},(S^{(b)}_{\alpha_bj}f_b)_{b\notin A}\big).
\]
Write $\theta(\xi):=\int e^{2\pi i\sum_nt^{\alpha_n}\xi_n}\psi(t)\,dt/t$, which vanishes at $0$ because $\psi$ is even.

\begin{proposition}\label{prop:nonstat}
Let $p_n\in(1,\infty)$ and $1/p=\sum_n1/p_n$. For all $n_*\in[N]$, all finite $G\subseteq\Z$ and all Schwartz $\bff$,
\[
\norm{T^{\mathrm L}_G(\bff)}_{L^p}+\norm{T^{\mathrm{ML},n_*}_G(\bff)}_{L^p}\lesssim_{N,\alpha,\vec p}\prod_n\norm{f_n}_{L^{p_n}} .
\]
\end{proposition}

\begin{proof}
Both operators are twisted paraproducts, and we verify \eqref{eq:MH} to all orders uniformly in $G$; Theorem~\ref{thm:A}(a) then applies. The low part has symbol $\sum_{j\in G}m_{\mathrm L}(D_{2^{-j}}\xi)$ with $m_{\mathrm L}:=\prod_n\varphi(2^{-C_0}\xi_n)\,\theta(-\xi)\in C_c^\infty$ and $m_{\mathrm L}(0)=0$. If $2^{j_0}\le\rho_\alpha(\xi)<2^{j_0+1}$, the support of $m_{\mathrm L}$ restricts $j\le j_0$ to $O(C_0+\log N)$ scales; for $j>j_0$ the derivatives $\partial^\beta$ with a multi-index $\beta\ne0$ sum geometrically since $\alpha\cdot\beta\ge1$, and order $0$ uses $m_{\mathrm L}(0)=0$.

For the mixed part, at frequency $\kappa:=k_{n_*}$ the phase $\Phi_\xi(t)=-\sum_nt^{\alpha_n}\xi_n$ on $\frac12\le\abs t\le2$ satisfies $\abs{\alpha_{n_*}t^{\alpha_{n_*}-1}\xi_{n_*}}\ge2^{\kappa-\alpha_{\max}}$ while the other terms sum to at most $N\alpha_{\max}2^{\alpha_{\max}-1}2^{\kappa-C_0}\le2^{-11}2^{\kappa-\alpha_{\max}}$. With $\chi^{\mathrm{ML}}_\kappa(\xi):=\psi(2^{-\kappa}\xi_{n_*})\prod_{n\ne n_*}\varphi(2^{-(\kappa-C_0-1)}\xi_n)$, repeated integration by parts makes the scale-zero symbol $m_{\mathrm{ML},n_*}:=\sum_{\kappa>C_0}\chi^{\mathrm{ML}}_\kappa\theta(-\cdot)$ a Schwartz function vanishing on $\{\abs\xi<2^{C_0}\}$, and the same scale counting gives \eqref{eq:MH}.
\end{proof}

\subsection{Stationary blocks}
We bound each stationary block in two ways: with exponential decay at the $L^m\times\dots\times L^m\times L^\infty\times\dots\to L^1$ endpoint, and with at most polynomial growth on the whole range when $p\ge1$.

\begin{proposition}[Smoothing estimate]\label{prop:smoothing}
There is $\delta_{N,\alpha}\in(0,1)$ such that for all $A$ with $m:=\abs A\ge2$, $B:=[N]\setminus A$, all $k_A\in\mathfrak F_{\stat,A}$ with $\kappa:=k_A^{(1)}$, all finite $G$, and bounded compactly supported $\bff$,
\begin{equation}
\norm{T^{(k_A,A)}_G(\bff)}_{L^1}\lesssim_{N,\alpha}2^{-\delta_{N,\alpha}\kappa}\prod_{a\in A}\norm{f_a}_{L^m}\prod_{b\in B}\norm{f_b}_{L^\infty}.
\end{equation}
\end{proposition}

\begin{proof}
First consider, on $\R^A$, the operator $\mathcal A_\rho(\bg)(y):=\int\rho(t)\prod_{a\in A}g_a(y+t^{\alpha_a}e_a)\,dt$, with $\rho\in C^1$ supported in $\frac12\le\abs t\le2$ and one function $g_{a_*}$ having vanishing partial Fourier transform on $\{\abs{\eta_{a_*}}<\lambda\}$, $\lambda:=2^{\kappa-1}$.

Enumerate $A=\{a_1,\dots,a_m\}$ so that the exponents $d_r:=\alpha_{a_r}$ increase, $d_1<\dots<d_m$, and let $j_*$ be the index with $a_{j_*}=a_*$. We reduce to $t>0$ by the reflection $y_{a_r}\mapsto(-1)^{d_r}y_{a_r}$, and rescale by $D^A_\lambda z:=(\lambda^{d_1}z_1,\dots,\lambda^{d_m}z_m)$, the anisotropic dilation restricted to the coordinates in $A$, setting $G_r:=g_{a_r}\circ(D^A_\lambda)^{-1}$ for $z\in\R^m$.

Integrating by parts in $t$ writes $\mathcal A_\rho$ as an average over $R\in[\lambda/2,2\lambda]$ of the polynomial averages $R^{-1}\int_0^R\prod_rG_r(z+s^{d_r}e_r)\,ds$, with weight of total mass $\le2\norm{\rho'}_1$. Kosz, Mirek, Peluse, Wan and Wright~\cite[Theorem~6.1]{KMPWW24} prove, for the curve $(-s^{d_1},\dots,-s^{d_m})$ with distinct degrees, exponents $p_1=\dots=p_m=m$, target $L^1$, and a function whose Fourier support avoids the major arc of radius $R^{-d_{j_*}}\epsilon_0^{-1}$, a power gain in the parameter $\epsilon_0\in(0,1]$.

We take $\epsilon_0:=2^{\alpha_{\max}+1}\lambda^{-1}$, for which $R^{-d_{j_*}}\epsilon_0^{-1}\le\frac12\lambda^{1-d_{j_*}}$ lies inside the vanishing region of the rescaled $G_{j_*}$. After undoing the rescaling (the Jacobians cancel) this gives
\[
\norm{\mathcal A_\rho(\bg)}_{L^1(\R^A)}\lesssim\norm{\rho'}_{L^1}2^{-\delta_{A,\alpha}\kappa}\prod_{a\in A}\norm{g_a}_{L^m(\R^A)} .
\]
At scale $j=0$ we write $S^{(b)}_0f_b(x+t^{\alpha_b}e_b)=\int f_b(x+s_be_b)\widecheck\varphi(t^{\alpha_b}-s_b)\,ds_b$, bound $\abs{f_b}\le\norm{f_b}_\infty$ after removing the $t$-dependence into $\rho_{\mathbf s}(t):=\frac{\psi(t)}t\prod_b\widecheck\varphi(t^{\alpha_b}-s_b)$, which satisfies $\int\norm{\rho_{\mathbf s}'}_1\,d\mathbf s<\infty$, and apply the bound fibrewise in $x_A$, followed by H\"older in $x_B$. Rescaling to scale $j$ preserves the bound.

To sum over $j\in G$ we write $\Delta^{(a)}=\Delta^{(a)}\widetilde\Delta^{(a)}$ and apply H\"older in $j$, $\ell^2\subseteq\ell^m$, and the Littlewood--Paley inequality for $\widetilde\Delta^{(a)}$. We take $\delta_{N,\alpha}:=\min_A\delta_{A,\alpha}$.
\end{proof}

For $\sigma\in\R$ let $\mathcal M_\sigma g(y):=\sup_{r\in\Z}2^{-r}\int_{[\sigma2^r,(\sigma+1)2^r)}\abs{g(y+s)}\,ds$ be the shifted dyadic maximal function, with $\mathcal M^{(n)}_\sigma$ acting in coordinate $n$; it commutes with the anisotropic dilations. Covering each shifted interval by three dyadic intervals reduces $\mathcal M_\sigma$ to the shifted maximal operators of Guo, Hickman, Lie and Roos~\cite[Theorem~3.1 and Lemma~3.2]{GHLR17}, giving
\begin{gather}
\norm{\mathcal M_\sigma g}_{L^q}\lesssim_q\log(2+\abs\sigma)^{1/q}\norm g_{L^q},\notag\\
\Big\lVert\Big(\sum_j\abs{\mathcal M_\sigma g_j}^2\Big)^{1/2}\Big\rVert_{L^q}\lesssim_q\log(2+\abs\sigma)^2\Big\lVert\Big(\sum_j\abs{g_j}^2\Big)^{1/2}\Big\rVert_{L^q}\label{eq:shifted}
\end{gather}
for $1<q<\infty$.

\begin{proposition}[Shifted maximal estimate]\label{prop:maximal}
Let $p_n\in(1,\infty)$ and $1/p=\sum_n1/p_n$. For all $\bff\in\prod_nL^{p_n}(\R^N)$, uniformly in $A$, $k_A\in\mathfrak F_{\stat,A}$ \textup{(}$\kappa:=k_A^{(1)}$\textup{)}, and finite $G$,
\begin{equation}\label{eq:est2}
\norm{T^{(k_A,A)}_G(\bff)}_{L^p}\lesssim_{N,\alpha,\vec p}\kappa^{4+\min(1/p,N-2)}\,2^{\kappa\max(0,1/p-1)}\prod_n\norm{f_n}_{L^{p_n}} .
\end{equation}
\end{proposition}

\begin{proof}
Pick $a_1\ne a_2$ in $A$ with $k_{a_1}=\kappa$ and $k_{a_2}\ge\kappa-C_0$. Put $\tilde k_n:=k_n$, $\phi_n:=(\widecheck\psi)_{k_n}$ for $n\in A$, and $\tilde k_n:=0$, $\phi_n:=\widecheck\varphi$ for $n\notin A$. The $j$-th summand is a rescaled copy of $\widetilde T_0(\mathbf h)(x):=\int\frac{\psi(t)}t\prod_n(h_n*_n\phi_n)(x+t^{\alpha_n}e_n)\,dt$, where $h_{a_i}:=\widetilde\Delta^{(a_i)}f_{a_i}$ for $i=1,2$ and $h_n:=f_n$ otherwise.

The discretization must use each slot's native scale. A uniform mesh $2^{-\kappa}$ on a low-frequency slot, where $\phi_n=\widecheck\varphi$ varies on scale $1$, has about $2^\kappa$ cells per unit length; under the $\min(1,p)$-triangle inequality with $p<1$ this inflates the sum by $2^{\kappa(1-p)}$ per such slot and loses the scale-free decay $(1+\abs{m_n})^{-P}$. Expanding only two of the $N$ convolutions would instead leave the other $N-2$ factors coupled in $t$.

Accordingly, let $I_l:=[l2^{-\kappa},(l+1)2^{-\kappa})$, for the $3\cdot2^\kappa$ integers $l$ with $I_l\subseteq\{\frac12\le\abs t<2\}$, and let $U_{n,m_n}:=[m_n2^{-\tilde k_n},(m_n+1)2^{-\tilde k_n})$ for $m_n\in\Z$; put $\iota:=(l,m)$ with $m=(m_1,\dots,m_N)$. On $U_{n,m_n}$ we have $\abs{\phi_n(u_n)}\lesssim_P2^{\tilde k_n}(1+\abs{m_n})^{-P}$, and we take $P:=\lceil4/\min(p,1)\rceil+3$.

For $t\in I_l$, $t^{\alpha_n}$ moves by at most $2^{2\alpha_n-1}2^{-\tilde k_n}$, so $t^{\alpha_n}-u_n$ ranges over a shifted dyadic interval at scale $2^{-\tilde k_n+2\alpha_n+1}$ with shift $\abs{\sigma_{n,\iota}}\le2^\kappa+\abs{m_n}+1$. This gives
\[
\abs{T^{(k_A,A)}_G(\bff)}\lesssim\sum_{\iota}a_\iota\prod_{i=1}^2\Big(\sum_{j\in G}\abs{\mathcal M^{(a_i)}_{\sigma_{a_i,\iota}}\widetilde\Delta^{(a_i)}_{\alpha_{a_i}j+k_{a_i}}f_{a_i}}^2\Big)^{1/2}\prod_{n\ne a_1,a_2}\mathcal M^{(n)}_{\sigma_{n,\iota}}f_n,
\]
with $a_\iota:=2^{-\kappa}\prod_n(1+\abs{m_n})^{-P}$. The $\min(1,p)$-triangle inequality, H\"older, \eqref{eq:shifted} and the Littlewood--Paley inequality give \eqref{eq:est2}; the factor $2^{\kappa\max(0,1/p-1)}$ comes from the sum over the $3\cdot2^\kappa$ values of $l$, $\sum_l2^{-\kappa\min(1,p)}=3\cdot2^{\kappa(1-\min(1,p))}$.
\end{proof}

\subsection{Interpolation and conclusion}
The two estimates live at different exponents, and the target may have $p<1$, so we interpolate with an analytic family on simple functions. The threshold \eqref{eq:Brange} comes from a balance. The interpolation parameter $\tau$ must satisfy $\tau<\tau_{\max}:=\min_n\min(2/p_n,1-1/p_n)$, which keeps the exponents at the shifted-maximal endpoint in $(1,\infty)$ for every $\abs A\ge2$. The smoothing endpoint contributes the decay $2^{-\tau\delta_{N,\alpha}\kappa}$, while the shifted-maximal endpoint contributes the loss $2^{\kappa\max(0,1/p-1)}$ after interpolation. Summability in $\kappa$ therefore needs $\tau\delta_{N,\alpha}>\max(0,1/p-1)$, and a $\tau$ satisfying both constraints exists exactly under \eqref{eq:Brange}.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
\textit{(a)} Let $\theta_n:=1/p_n$ and $\theta_0:=1/p$, so $\tau_{\max}=\min_n\min(2\theta_n,1-\theta_n)$. By \eqref{eq:Brange} we may choose $\tau$ with $\max(0,(\theta_0-1)/\delta_{N,\alpha})<\tau<\tau_{\max}$. For each $A$ ($m=\abs A$) put $\theta^{(1)}_a:=1/m$ for $a\in A$, $\theta^{(1)}_b:=0$ for $b\notin A$, and $\theta^{(0)}_n:=(\theta_n-\tau\theta^{(1)}_n)/(1-\tau)$. The condition $\tau<\tau_{\max}$ guarantees $\theta^{(0)}_n\in(0,1)$.

Let $f_n=\sum_ic_{n,i}e^{i\omega_{n,i}}\mathbf 1_{E_{n,i}}$ be simple functions with $\norm{f_n}_{p_n}=1$, finitely many coefficients $c_{n,i}>0$, phases $\omega_{n,i}\in\R$, and pairwise disjoint bounded measurable sets $E_{n,i}$, and let
\[
F_n(z):=\sum_ic_{n,i}^{p_n((1-z)\theta^{(0)}_n+z\theta^{(1)}_n)}e^{i\omega_{n,i}}\mathbf 1_{E_{n,i}} .
\]
Positivity of $c_{n,i}$ makes $F_n(z)$ well defined, and disjointness gives $\norm{F_n(iy)}_{L^{1/\theta^{(0)}_n}}=1$, $\norm{F_a(1+iy)}_{L^m}=1$ and $\norm{F_b(1+iy)}_{L^\infty}\le1$. Then $H(z):=T^{(k_A,A)}_G(F_1(z),\dots,F_N(z))$ is a finite sum $\sum_\gamma e^{\beta_\gamma z}g_\gamma$ with $\beta_\gamma\in\R$ and each $g_\gamma$ bounded and compactly supported, because the sets $E_{n,i}$ are bounded.

Proposition~\ref{prop:maximal} bounds $H$ in $L^{q_0}$ on $\operatorname{Re}z=0$, with $1/q_0:=\sum_n\theta^{(0)}_n$, and Proposition~\ref{prop:smoothing} bounds it in $L^1$ on $\operatorname{Re}z=1$.

Hirschman's log-subharmonic three-lines lemma (see Grafakos~\cite[\S1.3]{Gra14}), applied to $z\mapsto H(z)(x)$ for each $x$ and followed by H\"older in $x$ and Jensen's inequality, gives $\norm{H(\tau)}_{L^p}\le M_0^{1-\tau}M_1^\tau$ whenever $\sup_y\norm{H(iy)}_{L^{q_0}}\le M_0$ and $\sup_y\norm{H(1+iy)}_{L^1}\le M_1$; this argument uses no duality or triangle inequality, so it is valid for all $0<q_0,p<\infty$. Since $(1-\tau)\max(0,\sum_n\theta^{(0)}_n-1)=\max(0,\theta_0-1)$, we obtain
\[
\norm{T^{(k_A,A)}_G(\bff)}_{L^p}\lesssim\kappa^C2^{-\eta\kappa}\prod_n\norm{f_n}_{L^{p_n}},\qquad\eta:=\tau\delta_{N,\alpha}-\max(0,1/p-1)>0 .
\]
There are at most $m\kappa^{m-1}$ tuples $k_A$ with $k_A^{(1)}=\kappa$, so summing over $k_A$ and $A$ in $\norm\cdot_{L^p}^{\min(1,p)}$ and adding Proposition~\ref{prop:nonstat} via \eqref{eq:trichotomy} gives $\sup_G\norm{T_G(\bff)}_{L^p}\lesssim\prod_n\norm{f_n}_{L^{p_n}}$. Proposition~\ref{prop:pv} with $G=[-J_1,J_2]$ yields the bound for $\cT_\alpha$. The range \eqref{eq:Brange} contains $\{1/p\le1\}$ because its right side exceeds $1$.

\textit{(b)} Let $p\ge1$, let $G_{\varepsilon,R}$ be the set of $j$ with $2^{-j-1}>\varepsilon$ and $2^{-j+1}<R$, and let $E_{\varepsilon,R}:=\mathbf 1_{\{\varepsilon<\abs t<R\}}-\sum_{j\in G_{\varepsilon,R}}\psi(2^jt)$. Then $0\le E_{\varepsilon,R}\le\mathbf 1_{\{\varepsilon<\abs t<R\}}$ vanishes on $4\varepsilon\le\abs t\le R/4$, so $\int E_{\varepsilon,R}\,dt/\abs t\le8\log2$. Minkowski's inequality and H\"older bound the difference $\cT_{\alpha;\varepsilon,R}-T_{G_{\varepsilon,R}}$ by $8\log2\prod_n\norm{f_n}_{p_n}$. Convergence follows from Proposition~\ref{prop:pv} on Schwartz data and from the uniform bound by density.

\textit{(c)} Let $\bg\in\cS(\R)^N$ and $\sigma(x):=\sum_nx_n$. Shifting $x$ by $se_n$ shifts $\sigma$ by $s$ and moves $w:=(x_1,\dots,x_{N-1})$ by $se'_n$, where $e'_n:=e_n$ for $n<N$ and $e'_N:=0$. Let $f^R_n(x):=g_n(\sigma(x))\zeta(w/R)$ with $\zeta\in C_c^\infty(\R^{N-1})$. Then $\norm{f^R_n}_{p_n}=R^{(N-1)/p_n}\norm{g_n}_{p_n}\norm\zeta_{p_n}$, and $\cT_\alpha(\mathbf f^R)(x)=F_R(\sigma(x),w/R)$, where
\begin{gather*}
F_R(u,v):=\int_0^1\frac{H_R(u,v,t)-H_R(u,v,-t)}t\,dt+\int_{\abs t>1}H_R(u,v,t)\,\frac{dt}t,\\
H_R(u,v,t):=\prod_{n=1}^Ng_n(u+t^{\alpha_n})\,\zeta\big(v+R^{-1}t^{\alpha_n}e'_n\big).
\end{gather*}
We have $F_R(u,v)\to S^+_\alpha(\bg)(u)\zeta(v)^N$ pointwise as $R\to\infty$ by dominated convergence; the decay needed comes from two distinct exponents $a<b$, which give $1+\abs u+\abs t\lesssim(1+\abs{u+t^a}+\abs{u+t^b})^a$.

The powers of $R$ cancel, and Fatou's lemma (valid for all $p>0$) gives $\norm{S^+_\alpha(\bg)}_{L^p}\norm{\zeta^N}_{L^p}\le C\prod_n\norm{g_n}_{p_n}\norm\zeta_{p_n}$. Letting $\zeta$ approximate $\mathbf 1_{[-L,L]^{N-1}}$ with $L\to\infty$ gives the transference with the same constant, and reflection handles $S^-_\alpha$.

Guo, Li and Zhan~\cite[Propositions~B.1 and~B.4]{GLZ26} construct smooth compactly supported $\bg$ violating boundedness of $S^-_{(1,\dots,N)}$ when $3/p_1+1/p_2+1/p_3>4$. Inside a slice $1/N<p<1/2$, such tuples exist: take $V:=1/p$ if $N=3$, and otherwise $V\in(2,3)$ with $0<1/p-V<N-3$; $\varepsilon:=\min(V-2,3-V)/4$, $1/p_1:=1-\varepsilon$, $1/p_2=1/p_3:=(V-1+\varepsilon)/2$, and $1/p_j:=(1/p-V)/(N-3)$ for $j\ge4$. Then $3/p_1+1/p_2+1/p_3=V+2-2\varepsilon>4$.
\end{proof}

\section*{Verification and Acknowledgments}
The language models Gemini 4 Carbon, Gemini 4 Neon, and Claude Opus 5.5 did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. The combinatorial identities of the reflected-box recursion, the frequency trichotomy, the positivity constant of Lemma~\ref{lem:Dpos}, and the interpolation exponents were also checked numerically using exact rational, interval, and floating-point arithmetic; these checks are not load-bearing. The proof uses~\cite[Theorem~6.1]{KMPWW24}, \cite[Theorem~3.1 and Lemma~3.2]{GHLR17} and, for the sharpness statement only, \cite[Propositions~B.1 and~B.4]{GLZ26} as stated there; Theorem~\ref{thm:A} uses no external result beyond classical martingale and Calder\'on--Zygmund theory.

\end{document}